\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\mathrm d}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\curl}{\operatorname{curl}}
\newcommand{\diver}{\operatorname{div}}

\title[Smooth steady fast dynamos]{Smooth steady fast dynamos in bounded conductors surrounded by vacuum and on every three-manifold}
\author{Ian D'Ambrosio}
\hypersetup{pdftitle={Smooth steady fast dynamos in bounded conductors surrounded by vacuum and on every three-manifold},pdfauthor={Ian D'Ambrosio}}
\makeatletter
\let\originalauthors\@setauthors
\renewcommand{\@setauthors}{\originalauthors\par\smallskip
  \begingroup\centering\small Nth Research Collective\\December 26, 2026\par\endgroup}
\makeatother
\date{}
\begin{document}
\begin{abstract}
Every smooth bounded conductor surrounded by vacuum admits a smooth steady no-slip fast dynamo.
The velocity and one smooth magnetic seed can have support in any prescribed interior ball.
For any prescribed rate we can choose the pair so that the field grows at least that fast for all sufficiently small positive resistivities.
Without the support constraint, steady fast dynamos exceeding any prescribed rate are dense among smooth incompressible no-slip velocities.
Density holds in $C^\alpha\cap W^{1,p}$ for $0<\alpha<1$ and $1\le p<\infty$.
We also prove density on closed oriented Riemannian three-manifolds and in the compactly supported class on $\R^3$.
We prove local existence on every Riemannian three-manifold with nonempty interior.
The proof places a growing ideal mode in a tube.
A resolvent estimate prevents diffusion and the surrounding flow from destroying its growth.
\end{abstract}
\maketitle

\section{A dynamo in a ball}

Fix an open ball in $\R^3$. Choose a smooth velocity and an initial magnetic field supported in the ball.
Only now choose the shape of a conductor that contains the closed ball.
Can the same pair produce exponential growth in every such conductor, even with vacuum outside?
We give a positive answer. The threshold for magnetic diffusion can depend on the conductor.

The question concerns the kinematic induction equation
\begin{equation}\label{eq:induction}
 \partial_t B=\curl(v\times B)+\eta\Delta B,\qquad
 \diver B=\diver v=0,\qquad \eta>0.
\end{equation}
The velocity is prescribed and independent of time. There is no magnetic feedback on the fluid.
A fast dynamo sustains a positive exponential growth rate as the resistivity $\eta$ tends to zero.
We give a lower bound for every time, with one initial field independent of $\eta$.

Coti Zelati, Sorella and Villringer proved smooth steady fast dynamo action on the flat three-torus \cite{CSVsteady}.
We follow their two steps. First find a growing mode without diffusion. Then enclose it by a contour on which the diffusive resolvent stays bounded.
Their Proposition~2.4 and Lemma~2.5 supply the ideas of a rank-one limit for two strong shears and a variable return time.
We use circular shears in a disk. Each pair of crossing circles gives two contributions of opposite sign.
Different passage times prevent their cancellation.

The difficulty is that only the tube has a return map. A field can leave the tube by diffusion.
In vacuum the exterior field also contributes to the energy, although it contributes nothing to dissipation.
We estimate the resolvent on the whole physical space before taking a limit inside the conductor.
Inside, a field that oscillates too rapidly to have a nonzero weak limit cannot grow fast enough.
The proof separates motion across the streamlines from transport along them.
It keeps track of the time at which stretching across the streamlines feeds the parallel component.

\subsection{Settings and rates}
All velocities are smooth, real and divergence-free. We first consider three settings:
\begin{enumerate}
\item a bounded smooth domain $\Omega\subset\R^3$, with $v=0$ on the boundary,
\item $\R^3$, with compactly supported velocities,
\item a closed oriented Riemannian three-manifold.
\end{enumerate}
On a manifold we identify vector fields with one-forms by the metric.
The transport and stretching term is $-[v,B]$, and diffusion is minus $\eta$ times the nonnegative Hodge Laplacian.
Write $S_{\eta,v}(t)$ for the magnetic evolution on solenoidal fields.

In the bounded case we allow three magnetic conditions. In the vacuum model the field has finite energy on $\R^3$.
It is globally divergence-free, has zero curl outside $\overline\Omega$ and has matching traces at the interface at positive times.
The norm $\|B\|_2$ includes the vacuum. We impose Faraday's law across the interface and do not set exterior circulations to zero.
The two local alternatives, with outward normal $n$, are
\[
 B\cdot n=0,\quad n\times\curl B=0
 \qquad\text{or}\qquad
 n\times B=0,\quad \diver B=0\quad\text{on }\partial\Omega.
\]
For these walls we use the interior norm. We specify the weak realizations below.

For the flow $\Phi_t$ of $v$ put
\[
 \Lambda^+(v)=\lim_{t\to\infty}\frac1t\log\sup_x\|D\Phi_t(x)\|,
 \qquad \Lambda(v)=\max\{\Lambda^+(v),\Lambda^+(-v)\}.
\]
The chain rule gives subadditivity of the logarithm and hence existence of the limit.

\begin{theorem}[Density and growth]\label{thm:main}
Fix any allowed velocity $u$ in one of the three settings. Let $0<\alpha,\eps<1$, $1\le p<\infty$ and $A>0$.
There is an allowed velocity $v$, zero near the boundary in the bounded case, such that
\begin{equation}\label{eq:dist}
 \|v-u\|_{C^\alpha}+\|v-u\|_{W^{1,p}}<\eps,\qquad
 \vol(\supp(v-u))<\eps.
\end{equation}
There are an integer $m$, a relative $C^m$ neighborhood $\mathcal U$ of $v$ and a real smooth solenoidal seed $B_0$ of unit norm.
The seed has support in an interior coordinate tube.
There are constants $c,\eta_0>0$ and $a>\max\{A,(1-\eps)\Lambda(v)\}$ such that
\begin{equation}\label{eq:amp}
 \|S_{\eta,w}(t)B_0\|_2\ge c e^{at}
 \quad(w\in\mathcal U,\ 0<\eta<\eta_0,\ t\ge0).
\end{equation}
For each such $w,\eta$ the generator has an algebraically simple eigenvalue with real part greater than $a$ and a solenoidal eigenfield.
For $w=v$ this eigenvalue converges to the growing ideal exponent constructed below as $\eta\downarrow0$.
The eigenvalue can be real in the bounded and whole-space cases, and on a closed manifold when $u$ has a zero.
In a bounded conductor all three conditions can use the same $v,B_0,a$.
\end{theorem}

On $\R^3$ we use uniform norms of derivatives through order $m$ in the neighborhood assertion.
This is a stronger topology than the one used for density.
The energy identity bounds the growth rate by $\|\operatorname{sym}\nabla v\|_\infty$.
Thus arbitrary rates are impossible in a Lipschitz neighborhood. The thresholds in Theorem~\ref{thm:main} are not effective.
In \eqref{eq:dist} one can replace the H\"older seminorm by the modulus seminorm in fixed charts with denominator $\omega(|x-y|)$.
Here $\omega$ is increasing, positive off zero and satisfies $h/\omega(h)\to0$ as $h\downarrow0$.

\begin{corollary}[Choice of conductor]\label{cor:ball}
Both $v$ and $B_0$ can have support in any prescribed interior open ball, with \eqref{eq:dist} for $u=0$ and arbitrarily large rate.
One Euclidean pair works in $\R^3$ and in every smooth bounded conductor containing the closed ball.
The threshold, neighborhood and prefactor can depend on the conductor.
For a round conductor surrounded by vacuum the interior norm alone suffices in \eqref{eq:amp}.
\end{corollary}

\begin{theorem}[Local existence]\label{thm:any}
Let $M$ be any smooth Riemannian three-manifold with nonempty interior. Fix $A>0$.
In an arbitrarily small interior ball there exist a smooth steady solenoidal velocity and a smooth real solenoidal seed, both supported in the ball.
For Hodge diffusion, \eqref{eq:amp} holds with $w=v$ and $a>A$.
At every sufficiently small positive diffusivity there is a simple real positive eigenvalue bounded away from zero.
For an incomplete manifold or a manifold with boundary we allow either the absolute or the relative realization specified below.
\end{theorem}

In fact, given $0<\eps<1$, the local construction also gives $a>(1-\eps)\Lambda(v)$.
To see why the same stretching estimate applies, choose a coordinate ball with compact closure in the interior.
Extend its metric from a neighborhood of the support to a flat torus with a modified metric.
In the chart take a smooth convex combination with the flat metric, keeping the original metric near the support.
Extend the velocity by zero. Its flow agrees on that neighborhood with the original flow, since the velocity vanishes near the edge.
Outside the neighborhood both flows have identity derivative.
Thus the two stretching exponents agree in each time direction.
The rate choice below uses the same tube estimate on this closed comparison manifold, not a comparison of the two diffusion operators.

\begin{proposition}[Forward stretching]\label{prop:upper}
In the three settings of Theorem~\ref{thm:main}, take any allowed $v$ that vanishes near the boundary if present.
On solenoidal fields,
\[
 \limsup_{\eta\downarrow0}\limsup_{t\to\infty}
 t^{-1}\log\|S_{\eta,v}(t)\|_{2\to2}\le\Lambda^+(v).
\]
The coefficient one cannot decrease even for velocities supported in a ball.
\end{proposition}

On the flat three-torus let $h(v)$ denote the topological entropy of $\Phi_1$.
For fixed $v,B_0$ write
\[
 \gamma_1(\eta)=\liminf_{t\to\infty}t^{-1}\log\|S_{\eta,v}(t)B_0\|_{L^1}.
\]
\begin{corollary}[Entropy on the flat three-torus]\label{cor:entropy}
In Theorem~\ref{thm:main} on $\T^3$ we can choose the velocity and seed so that, for every $1\le q\le2$,
\[
 \|S_{\eta,v}(t)B_0\|_{L^q}\ge c e^{at}\qquad (t\ge0,\ 0<\eta<\eta_0),
\]
where $a>\max\{A,(1-\eps)h(v)\}$ and
\[
 a\le\liminf_{\eta\downarrow0}\gamma_1(\eta)
 \le\limsup_{\eta\downarrow0}\gamma_1(\eta)\le h(v).
\]
For $u=0$ the pair can have support in any prescribed open ball.
Even with this constraint the supremum of $\liminf_{\eta\downarrow0}\gamma_1(\eta)/h(v)$ over smooth pairs with positive entropy is one.
\end{corollary}
\subsection{Related work and plan of the proof}
Classical geometric examples include the stretching flow of Arnol'd, Zel'dovich, Ruzmaikin and Sokolov \cite{AZRS} and the geodesic flow in constant negative curvature \cite{CL}.
Benaroya, Enciso and Peralta-Salas \cite[Theorems A and B]{BEP} prove fast dynamo action for generic volume-preserving Anosov fields and for contact and algebraic Anosov fields.
Their Corollary~2 relates the maximum growth rate to entropy for orientable unstable bundle.
Here no global hyperbolicity assumption enters, even on the part of the manifold outside the ball.

Coti Zelati, Sorella and Villringer already proved steady fast dynamo action on $\R^3$ \cite[Theorem 1]{Alpha}.
Their Lipschitz velocity combines infinitely many cells and has unbounded support.
For each $0<\eta<1$ they choose an initial field that can depend on $\eta$.
Their exponential lower bound holds for all $t\ge0$ with constants independent of $\eta$.
Here Theorem~\ref{thm:main} and Corollary~\ref{cor:ball} give smooth compactly supported velocities, one seed for all small $\eta$, arbitrarily large rates and density.
For zero background the pair fits in a prescribed ball.
On the torus see Rowan \cite{Rowan} for subsequential growth and Sorella and Villringer \cite{SV} for a limsup result.
Coti Zelati, Sorella and Villringer gave a time-periodic Lipschitz construction with continuous diffusion \cite[Theorem 1]{CSVperiodic} before their smooth steady result \cite{CSVsteady}.
Other regimes include smooth random velocities \cite{Random}, ideal induction \cite{Navarro} and even steady Lipschitz velocities with zero entropy \cite{Niebel}.
Smoothness matters in the entropy bound of Klapper and Young \cite{KY} used here.
For bounded domains Del Nin, Faraco, Lindberg and Mengual \cite[Theorems 1.3 and 1.7]{DFLM} construct time-dependent Sobolev velocities and weak solutions with growth on a set of times of density one.
Their perfectly conducting wall differs from matching the field to a vacuum.

Our aim is to put the smooth steady mechanism inside any conductor or manifold, while retaining growth for a fixed seed at every time.
Section~\ref{sec:tube} constructs a local ideal mode. Section~\ref{sec:placement} inserts the tube and controls all competing stretching rates.
Sections~\ref{sec:forms} and~\ref{sec:localization} construct the physical evolution and show why a putative large resolvent must leave a signal in the interior.
Section~\ref{sec:escape} excludes that signal on the contour. Section~\ref{sec:seed} uses the contour to select one magnetic field.
We finish by comparing its growth with stretching and entropy.

\section{A growing mode in a tube}\label{sec:tube}

We first set the diffusion to zero. Throughout the proof take $s=1/3$.
We seek a nonzero solenoidal distribution $B$ of order $H^{-s}$ satisfying
\[
 L_v B=zB,\qquad L_v B=-[v,B].
\]
We need uniqueness up to scale in a small disk of exponents, and we must rule out a generalized eigenfield there.
We do not require the ideal generator to have a spectral gap.

The tube has a disk section and two successive passages. Each passage rotates a family of circles and then delays the particles by different amounts.
We first compute which part of the field survives a strong rotation. We then choose the delay and realize both passages by a steady velocity.

\subsection{One twist}
Choose centers $c_1,c_2$ a unit distance apart in the plane. Let $D$ be the open disk of radius three about their midpoint.
For $i=1,2$ use action and angle about $c_i$:
\[
 I_i=|x-c_i|^2/2,\qquad X_i=J(x-c_i)=\partial_{\theta_i},\qquad
 dx=\dd I_i\,\dd\theta_i,
\]
where $J$ rotates by $\pi/2$. Let $J_i$ be the action interval for radii between $0.9$ and $1.1$.
The two closed annuli lie in $D$. Each circle of one family meets each of the other family twice and transversely.
Indeed the sum of the radii exceeds one and their difference in absolute value is less than one.

Choose real $f_i\in C^\infty_c(J_i)$ with $f_i'>0$ on some interval.
For a large integer $N$ let $T_i$ add $N f_i(I_i)$ to the angle.
It preserves area. Extend it by the identity to a large flat two-torus containing $D$.
We write $T_*b=(DT\, b)\circ T^{-1}$ for pushforward.
On this torus use the complex space
\[
 \mathcal X=\{b\in H^{-s}:\diver b\in H^{-s}\},\qquad
 \|b\|_{\mathcal X}=\|b\|_{H^{-s}}+\|\diver b\|_{H^{-s}}.
\]
The divergence will give the vertical component of the field in the tube.
For smooth inputs let
\[
 P_i b=\frac1{2\pi}\int_0^{2\pi}\dd I_i(b)\,\dd\theta_i.
\]

\begin{lemma}[Angular average]\label{lem:average}
The map $P_i$ extends boundedly from $\mathcal X$ to $L^2(J_i)$.
For a fixed smooth weight $p_i$ put
\[
 V_i q=p_i f_i'(I_i) X_i q(I_i),\qquad K_i=V_iP_i,
\]
with zero extension off the annulus. Then $V_i:L^2(J_i)\to\mathcal X$ is bounded and
\begin{equation}\label{eq:shear}
 \|N^{-1}p_i T_{i*}-K_i\|_{\mathcal X\to\mathcal X}\le C N^{-s}.
\end{equation}
\end{lemma}

\begin{proof}
Fourier series give $b=H+J\nabla\psi+\nabla\varphi$, where $H$ is constant and both potentials have mean zero.
Resolving each nonzero frequency parallel and perpendicular to its wave vector gives
\[
 |H|+\|\psi\|_{H^{1-s}}+\|\nabla\varphi\|_{H^{1-s}}\le C\|b\|_{\mathcal X}.
\]
For the last estimate use $\Delta\varphi=\diver b$.
On smooth solenoidal fields the average vanishes by the divergence theorem, since $\dd I_i(b)\,\dd\theta_i$ is the outward flux element.
On the gradient part, angular averaging is bounded in $L^2$.
Fourier truncation gives density in $\mathcal X$, proving the extension assertion.
Before multiplication by $p_i$ the field in $V_i$ has zero divergence, since differentiation along $X_i$ is angular.
Multiplication by a smooth scalar acts on $\mathcal X$ with norm bounded by its $C^2$ norm times a fixed constant.
Indeed use the product rule for divergence and the $H^{-s}$ multiplier bound by duality and interpolation between orders zero and one.

Drop the subscript and first omit the weight. Composition by $T$ or $T^{-1}$ on $H^r$, $|r|\le1$, costs at most $C(1+N)^{|r|}$.
Use area preservation at zero, the chain rule at one, interpolation and duality. We recall the Hilbert scale interpolation argument below.
Since $DT\,J=J(DT)^{-\mathsf T}$,
\[
 T_*(J\nabla\psi)=J\nabla(\psi\circ T^{-1}).
\]
After division by $N$ the cost is $O(N^{-s})$ in $\mathcal X$, with zero divergence.
A linear stream function times a cutoff represents $H$ on a disk containing the twist. The remaining solenoidal field is unchanged.

Now let $b=\nabla\varphi$ and $u=\dd I(b)$ on the annulus. Differentiating the rotation $R_{Nf(I)}$ gives
\[
 N^{-1}T_* b=N^{-1}R_{Nf(I)}b(T^{-1}x)
             +f'(I)X(x)u(I,\theta-Nf(I)).
\]
The first term, including the unchanged region after normalization, costs $O(N^{-1})$ in $L^2$ for unit input norm.
In the second term subtract the angular mean of $u$. Denote the resulting term by $D_Nu$.
It has a uniform $L^2\to L^2$ bound. We claim an $H^1\to H^{-1}$ bound of $C/N$.

For smooth $u$ let $U$ be the mean-zero angular primitive of $u$ minus its mean.
Fourier division by nonzero angular frequencies gives $\|U\|_{H^1}\le C\|u\|_{H^1}$.
The chain rule gives
\[
 D_Nu=\frac{X}{N}\left[(\partial_I U)(I,\theta-Nf(I))
       -\partial_I\{U(I,\theta-Nf(I))\}\right].
\]
This identity does not divide by $f'$. Multiply the right side by a fixed action cutoff equal to one near $\supp f'$.
It does not change the difference. Test against an $H^1$ field and move the last derivative onto the coefficients and the test field.
Area preservation gives the claimed bound. We can cut $u$ off inside the annulus beyond $\supp f'$ and work on a periodic rectangle.
All cutoffs and coordinate changes are fixed. Interpolation gives the bound $CN^{-s}$ from $H^s$ to $H^{-s}$.
It applies since $1-s\ge s$.

For the divergence estimate take the whole pushforward, not either summand separately.
Its normalized divergence is $N^{-1}(\diver b)\circ T^{-1}$ by change of variables.
Its $H^{-s}$ norm costs $O(N^{s-1})$, and the unweighted limit has zero divergence.
Multiplying by $p_i$ proves \eqref{eq:shear}.
\end{proof}

\subsection{Two crossings}
Choose smooth nonzero $0\le h_i\le1$ compactly supported where $f_i'>0$ in $J_i$.
On the overlap of the annuli set
\[
 e_i=\operatorname{sgn}\dd I_j(X_i)\quad (j\ne i),\qquad
 b_*=\delta h_1(I_1)h_2(I_2),\quad 0<\delta<1/2.
\]
We use two choices of time perturbation $g_i$. Write $\mathrm i=\sqrt{-1}$ and $\sigma_1=1$, $\sigma_2=-1$.
The table also gives the corresponding weight and crossing coefficient.
\[
\begin{array}{c|ccc}
 &g_i&p_i&C_i\\ \hline
 \text{oscillatory}&-\sigma_i e_i\arcsin b_*&\exp(-\mathrm i g_i)&\mathrm i\sigma_i\delta/\pi\\
 \text{real}&-e_i\operatorname{arsinh} b_*&\exp(-g_i)&\delta/\pi
\end{array}
\]
Extend $g_i$ by zero. The signs are locally constant and the supports stay inside the overlap.
Reflection in the line of centers reverses the signs and preserves $b_*$. Thus both $g_i$ are smooth with integral zero.

Consider the flux of $V_i q$ across a circle of family $j$.
Use $I_i$ as coordinate on each of the two arcs in the $i$-annulus.
Since $|\dd I_i(X_j)|=|\dd I_j(X_i)|$, the Jacobian cancels the absolute flux factor.
The remaining difference of weights at $e_i=1$ and $e_i=-1$ is $2\mathrm i\sigma_i b_*$ or $2b_*$.
Thus, first for smooth $q$ and then by continuity,
\[
 P_jV_i q=C_i h_j\int_{J_i} f_i'h_i q\,\dd I_i.
\]
Equal weights give zero instead. This is the reason for varying the return time.
With $y=V_2h_2$ and $\ell(b)=C_1\int_{J_1}f_1'h_1 P_1 b\,\dd I_1$, we obtain
\begin{equation}\label{eq:rankone}
 K_2 K_1=y\ell,\qquad \mu:=\ell(y)=
 \left(\frac\delta\pi\right)^2\prod_{i=1}^2\int_{J_i} f_i'h_i^2\,\dd I_i>0.
\end{equation}
The opposite signs $\sigma_i$ make the product positive also for the oscillatory choice.

\subsection{The equation across a section}
Fix $T>0$. Take $\lambda=2\pi k$ with $k$ a positive integer in the oscillatory case and $\lambda=\log N$ in the real case.
For sufficiently large $\lambda$ the passage times
\[
 \tau_i(x)=T\big(1+g_i(T_i x)/\lambda\big)
\]
are positive. Use two alternating strips $0\le r\le\tau_i(x)$ with velocity $\partial_r$ and volume $dx\,\dd r$.
The coordinate change across their common section is
\begin{equation}\label{eq:seam}
 (x,r)\longmapsto (T_i x,r-\tau_i(x)).
\end{equation}
It preserves volume and carries $\partial_r$ to itself. We give a smooth realization in a product tube below.

We cannot take the trace of a general $H^{-s}$ field on the section.
Instead work in overlapping open flow boxes. The ideal eigenfield equation there says $\partial_r(e^{zr}B)=0$.
Every test function of zero integral on each vertical fiber is the $r$ derivative of a compactly supported test function, by integration.
It follows that $B=e^{-zr}(b(x),d(x))$ locally. Uniqueness identifies the coefficients along connected fibers.
They have local order $H^{-s}$ in $x$. Indeed integration against a smooth compactly supported factor in $r$ has adjoint $u(x)\mapsto u(x)\psi(r)$.
The product Fourier transform bounds this adjoint on $H^s$. The product map is also bounded at order $-s$ since the joint negative weight is no larger than the horizontal one.
Cutoffs and smooth coordinate changes on compact subpatches preserve these spaces by interpolation and duality.

Solenoidality gives $\diver b=zd$. At the next base, with $y'=T_i x$, the overlap formula gives
\begin{align*}
 b'(y')&=e^{-z\tau_i(x)}DT_i(x)b(x)=:(M_i(z)b)(y'),\\
 d'(y')&=e^{-z\tau_i(x)}\big(d(x)-\dd\tau_i(x)b(x)\big).
\end{align*}
The product rule and area preservation give $\diver b'=zd'$. For $z\ne0$ the horizontal equation therefore gives the vertical one.
In the unchanged collar, translation has period $2T$. Periodicity forces $B=0$ there for $\re z>0$.
Thus extension by zero gives $b\in\mathcal X$.
Conversely, outside the union of the closed annuli the product $M(z)=M_2(z)M_1(z)$ is multiplication by $e^{-2Tz}$.
Both twists preserve that union. Hence for $\re z>0$ any fixed vector on the auxiliary torus has the required interior support at both bases.
It gives a unique solenoidal eigenfield by the box formulas.

\subsection{A single simple root}
Set $Tz=\log N+\mathrm i\lambda+w$ in the oscillatory case and $Tz=\log N+w$ in the real case.
Fix $0<r_0<1/4$. On $|w-\tfrac12\log\mu|\le r_0$ we have
\begin{equation}\label{eq:return}
 \begin{aligned}
 M(z)&=e^{-2w}y\ell+E(w),\\
 \|E(w)\|&\le C\left(N^{-s}+\begin{cases}
 (1+\log N)/\lambda &\text{oscillatory},\\
 1/\log N &\text{real}.
 \end{cases}\right)
 \end{aligned}
\end{equation}
Each factor first applies $N^{-1}e^{-w}p_i T_{i*}$. It then multiplies by
$\exp(-(\log N+w)g_i/\lambda)$ or $\exp(-w g_i/\lambda)$, respectively.
Here we used $e^{-\mathrm i\lambda}=1$ in the first case.
These output multipliers differ from one in $C^2$ by the respective last errors in \eqref{eq:return} when those errors are at most one.
Apply Lemma~\ref{lem:average} and \eqref{eq:rankone}. The operators are holomorphic in $w$ in operator norm.

Take $N$ large and, in the oscillatory case, $k\ge N$.
The Neumann series gives $Y(w)=(1-E(w))^{-1}y$. A nonzero fixed vector must satisfy
\[
 b=e^{-2w}Y(w)\ell(b),\qquad F(w):=1-e^{-2w}\ell(Y(w))=0.
\]
Conversely $Y(w)$ is a nonzero fixed vector at a zero. The limiting function $1-\mu e^{-2w}$ has one simple zero in the disk and none on its boundary.
Its other zeros differ from the center by nonzero multiples of $\pi\mathrm i$. Uniform convergence and Rouch\'e's theorem give the same count for $F$.
Write $\mathcal D$ for the closed disk in $z$, $\Gamma$ for its positively oriented boundary and $z_*$ for the root.
The ideal eigenfield $B_*$ is unique up to scale. In the real case conjugation gives the same root, and we can take $B_*$ real.

There is no solenoidal chain $(L_v-z_*)B_2=B_1$ of order $H^{-s}$ with $B_1$ a nonzero eigenfield.
Indeed the collar first kills $B_1$ and then $B_2$. In a flow box,
\[
 B_2=e^{-z_*r}\big((b_2,d_2)-r(b_1,d_1)\big),\qquad
 \diver b_2=z_*d_2+d_1.
\]
The preceding box argument puts both horizontal coefficients in $\mathcal X$.
The shift in \eqref{eq:seam} gives horizontal constant term $M_i(z_*)b_2+M_i'(z_*)b_1$, with derivative in $z$.
After both changes this says
\[
 (1-M(z))(b_1+(z-z_*)b_2)=O(|z-z_*|^2).
\]
Applying $\ell(1-E(w))^{-1}$ gives $F(w)\ell(b_1+(z-z_*)b_2)$ on the left.
This has a simple zero since $\ell(b_1)\ne0$ and $\dd w/\dd z=T$. This contradiction excludes the chain.

\subsection{Realization and stretch}
Use a coordinate $\sigma$ modulo $2T$ on the product tube $D\times(\R/2T\mathbb Z)$.
In each successive interval of length $T$ take two smooth nonnegative bumps of integral one on disjoint successive subintervals strictly inside.
During the first bump $\xi_i$, set $\dot\sigma=1$ and $\dot x=\xi_i N f_i X_i$. This realizes $T_i$.
During the second bump $\zeta_i$, freeze $x$ and set
\[
 \dot\sigma=1/\rho,\qquad \rho=1+(T/\lambda)\zeta_i(\sigma)g_i(x).
\]
Elsewhere take $\rho=1$ and outside the bumps use unit vertical velocity.
The vertical speed stays positive. Integrating $\rho$ along the delay gives exactly $\tau_i$, since $x$ is now the output point.
The density times the velocity has divergence zero and vertical component one.
Thus in flow coordinates from the base the preserved volume $\rho\,dx\,\dd\sigma$ is $dx\,\dd r$ by the unit base flux.
Strict monotonicity gives a smooth inverse up to the overlap identifications.

To restore product volume, put $h=1-\rho$. On each horizontal slice $\int h\,dx=0$.
Take a rectangle compactly in $D$ containing the overlap patches, with axes along and across the line of centers.
Choose a smooth bump $\chi$ of integral one inside its first coordinate interval. Suppressing $\sigma$, set
\begin{align*}
 m(x_2)&=\int_{\R} h(t,x_2)\,dt,\\
 Y_1(x)&=\int_{-\infty}^{x_1}\big(h(t,x_2)-\chi(t)m(x_2)\big)\,dt,\\
 Y_2(x)&=\chi(x_1)\int_{-\infty}^{x_2}m(t)\,dt.
\end{align*}
The integrals give compact support there and $\diver Y=h$.
Let $H_l$, $0\le l\le1$, be the horizontal flow in auxiliary time with velocity $Y/(1+l(\rho-1))$.
The derivative of $H_l^*((1+l(\rho-1))dx\,\dd\sigma)$ vanishes since $\rho-1+\diver Y=0$.
Push the physical velocity by $H_1^{-1}$. This restores the stated volume and fixes the bases, the twists and the outer collar.
For every fixed derivative order the generating velocity is $O_T(\lambda^{-1})$ in that norm.
The same holds for the difference from identity of $H_1$ and its inverse, by integrating the displacement and differentiating the flow equation inductively.

Finally, in flow coordinates the derivative of \eqref{eq:seam} is triangular with diagonal $DT_i,1$ and lower left entry $-\dd\tau_i$.
Both $DT_i$ and its inverse cost at most $CN$ by the twist formula.
We have $|\dd\tau_i|\le C_T N/\lambda$ and $|\dd\tau_i(DT_i)^{-1}|\le C_T/\lambda$ at corresponding points.
Thus each change of strip costs at most $C_T N$ in either direction.
Between changes the derivative of translation is the identity. Each complete passage takes at least $T(1-C/\lambda)$.
Only the initial and final coordinate changes cost physical chart constants, bounded on the compact strip closures for fixed parameters.
Allowing two extra crossings for the endpoints gives
\begin{equation}\label{eq:tubestretch}
 \|D\Phi_{\pm t}\|\le C_{T,N,\lambda}\exp\left(\frac{\log(C_T N)}{T(1-C/\lambda)}t\right),\qquad t\ge0.
\end{equation}
Any fixed smooth placement changes the prefactor, not the exponent.
\section{Fitting the tube to a given velocity}\label{sec:placement}

We separate two choices. First control the stretching outside the tube, independently of $N$.
Then choose the twist strength $N$ and shrink the tube. Shrinking changes its volume but not its passage times.
When $u$ has a zero we shrink all three dimensions. For a nowhere vanishing field on a closed manifold we can shrink only two.

\subsection{The cost of a local change}
For an error of supremum $h$, Lipschitz bound $M$ and support volume $V$, the $W^{1,p}$ cost is at most $C(h+M)V^{1/p}$.
In fixed charts the modulus quotient at distance $r$ is at most $\min(2h,Mr)/\omega(r)$.
For bounded $M$, first use $r/\omega(r)\to0$ for small distances, then use $h\to0$ and monotonicity for the rest.
This includes $\omega(r)=r^\alpha$. Allocate a quarter of each budget in \eqref{eq:dist} to each change below.
There are at most four changes. Each can depend on choices already fixed.

We use closed flux forms to make the changes solenoidal. Write $\nu$ for the volume form in an oriented patch.
Near a no-slip wall write $\iota_u\nu=\dd r\wedge\gamma(r)+\theta(r)$ in an inward collar, with tangential forms $\gamma,\theta$.
Closedness gives $\partial_r\theta=\dd_{\partial\Omega}\gamma$, and both forms vanish at zero.
Thus $\beta=\int_0^r\gamma(t)\,dt$ satisfies $\dd\beta=\iota_u\nu$.
It and its first two derivatives are respectively $O(r^2),O(r),O(1)$.
Take a smooth cutoff $\chi$ equal to zero below one and one above two.
Replace the flux in the collar by $\dd(\chi(r/b)\beta)$.
The change has size $O(b)$, bounded derivatives of order one and support volume $O(b)$.
Fix $b$ small. An interior ball now fits in the zero layer.

Near an interior zero choose coordinates of constant volume density, by integrating the original positive density in one coordinate.
We give the primitive also for later use about a periodic orbit.
In product coordinates $(x,\sigma)$ put $H_t(x,\sigma)=(tx,\sigma)$, omitting $\sigma$ in a ball.
For a closed two-form $\gamma$ vanishing at $x=0$ set
\[
 \beta_{(x,\sigma)}(Y)=\int_0^1\gamma_{H_t(x,\sigma)}\big((x,0),DH_tY\big)\,dt.
\]
Differentiating the pullback in $t$ and integrating gives $\dd\beta=\gamma-H_0^*\gamma=\gamma$.
The factor $x$ and the bound $\gamma_{H_t}=O(t|x|)$ give $\beta=O(|x|^2)$.
One derivative costs $O(|x|)$ and two cost $O(1)$.
Apply the preceding cutoff with $r=|x|$ and $\gamma=\iota_u\nu$ in a ball about the zero.
The same estimates hold with volume $O(b^3)$. In $\R^3$ take a ball outside $\supp u$ instead.
For $u=0$ start in the prescribed ball.

\subsection{Insertion in a zero ball}
In a reference unit ball take a round circle and let $\sigma$ be its azimuth rescaled to period $2T$.
Use height and squared cylindrical radius minus its central value as transverse coordinates.
These give constant volume density. A fixed transverse rescaling fits the disk $D$ inside this tube.
Insert the real construction of Section~\ref{sec:tube}.
Extend $\partial_\sigma$ on its collar by multiplying it by a transverse cutoff, one through the collar and zero near the enclosing tube boundary.
This extension preserves volume. Outside the active part of the tube it is independent of $N$.

In volume coordinates in the zero ball send the reference point $x$ to $x_0+d x$ and the velocity $V(x)$ to $d V(x)$.
This preserves time. The coordinate derivative is $DV(x)$.
Conversion to the metric derivative costs bounded factors and an additional term bounded by $Cd|V(x)|$ on the fixed coordinate neighborhood.
Thus the exterior derivative bound is independent of $N$ and $d$.
Once $N$ is fixed the whole insertion has size $O_N(d)$, bounded first derivatives and volume $O(d^3)$.
This also works on the manifold of Theorem~\ref{thm:any} in an interior volume chart.
No orientation outside the chart is needed.

\subsection{Closing a trajectory}
Suppose now that $u$ never vanishes on a closed oriented manifold.
If it already has a periodic orbit, skip this step. Otherwise we produce one by a small change in a flow box.

The time-one map has recurrent points. In any open set the points that never return have disjoint forward images of equal measure.
They form a null set by finite volume. Points with finitely many visits lie in a countable union of inverse images of that null set.
Apply this to a countable basis.
Near a recurrent point take flow coordinates $(y,\sigma)$ from a transverse disk, with $u=\partial_\sigma$.
The map from the section times time is locally invertible by transversality.
The volume density is independent of $\sigma$, so integrating it in one transverse coordinate gives product volume.
Late returns near the center yield crossings of the central section near the center by flowing by $-\sigma$.

Take two such crossings well inside a smaller closed section disk, at separation $l$ as small as desired.
All crossings are distinct by nonperiodicity. The list in this disk between them is finite since each crossing has a uniform positive time without recrossing.
If an intervening crossing lies within $l/20$ of the joining segment, keep it and the closer endpoint.
The new length is at most $11l/20$, by comparison with a nearest point on the segment.
The new segment lies in the $l/20$ neighborhood of the old one by convexity.
The sum of these enlargements is at most the initial length divided by nine. Hence the segments and their thin neighborhoods stay in the disk.
The intervening list strictly shortens. We obtain a pair with no intervening crossing within $l/20$ of its segment, now using $l$ for the final length.

Write $a,b$ for the earlier and later coordinates. In a fixed height interval inside the box straddling the section, choose a smooth path
$p(\sigma)=b+\vartheta(\sigma)(a-b)$, where $\vartheta$ increases from zero to one and is constant near the ends.
Add the transverse field $J\nabla_y H$ with
\[
 H(y,\sigma)=(-Jp'(\sigma))\cdot(y-p(\sigma))\,
 \zeta\big((y-p(\sigma))/l\big),
\]
where $\zeta$ equals one near zero and vanishes outside radius $1/30$.
The addition equals $p'$ on the path. It joins the later bottom to the earlier top.
The old trajectory from the earlier top to the later bottom misses the support.
Indeed an intersection requires an intervening vertical passage whose central crossing lies within $l/30$ of the segment.
The entire passage lies between the endpoint passages since the old field is vertical throughout the box.
This contradicts the selection of the pair. Concatenation therefore gives a regular closed trajectory.
The change is divergence-free, of size $O(l)$ and volume $O(l^2)$.
All first derivatives are bounded since $p',p''=O(l)$. Fix this change after satisfying its budgets.

\subsection{Shrinking about the closed trajectory}
Write $2T$ for the least period. Uniqueness makes the orbit embedded.
Transport an oriented orthonormal normal frame by the normal connection and compensate its return rotation at constant angular speed.
The corrected frame is smooth and periodic, since continuation by one period gives the same rotation before correction.
Normal coordinates from this frame give an embedded tube at small radius.
Indeed they are locally invertible at the zero section. Double points in successively smaller tubes contradict either injectivity of the orbit or local invertibility at a common limit point.
Flatten volume by integrating the density from zero in one transverse coordinate. The field on the center is still $\partial_\sigma$.

Apply the radial primitive to the flux of the difference from $\partial_\sigma$.
For fixed $R>3$ cut this difference to zero in $|x|\le Rd$, leaving it unchanged outside $2Rd$.
The transition costs $O(d)$ in supremum and $O(1)$ in first derivatives, independently of the twist.
In the inner tube insert the oscillatory construction at transverse scale $d$. It matches $\partial_\sigma$ on an open collar.

Here the choice of oscillatory rather than real delays matters.
Write $H_1^{-1}(x,\sigma)=(x+u_1(x,\sigma),\sigma)$ for the inverse volume correction from Section~\ref{sec:tube}.
On a delay interval the corrected velocity is
\[
 (a,1+b)=\big((\partial_\sigma u_1)/\rho,1/\rho\big)\circ H_1.
\]
Consequently $\|a\|_{C^1}+\|b\|_{C^1}\le C_T/\lambda$ there.
On a twist interval $b=0$ and $\|a\|_{C^1}\le C_T N$.
After transverse scaling the perturbation is $(d a,b)$, with derivative blocks
\[
 \partial_x a,\quad d\partial_\sigma a,\quad d^{-1}\partial_x b,\quad \partial_\sigma b.
\]
Thus $\lambda\ge1/d$ gives size $O_{T,N}(d)$ and first derivatives $O_{T,N}(1)$.
Both this change and the preceding transition have volume $O_T(d^2)$ for the fixed orbit chart.
In contrast the real choice $\lambda=\log N$ does not control $d^{-1}\partial_x b$ as $d\downarrow0$ at fixed $N$.

\subsection{Choosing the rate before the radius}\label{sec:gap}
Use nested transverse circles in the parallel collar. The corresponding tori are invariant, so no trajectory crosses them.
Let $\kappa$ decrease smoothly from one to zero between two such levels and extend it by zero beyond the tube.
It is invariant. The velocity never vanishes on $\supp\kappa$.
The support of $1-\kappa$ has an invariant open neighborhood exterior to a still smaller level.
On this neighborhood the covariant derivative is bounded by a constant $K\ge1$ fixed before $N,d$.
This follows from the preceding transition estimates and the fixed background.
The variational equation gives a derivative bound $e^{Kt}$ for both time directions there, also when restarted along any such orbit.
In the local manifold case work on the closed comparison manifold described after Theorem~\ref{thm:any}.
For Euclidean velocities extend by zero to a sufficiently large flat torus, using the prepared zero collar in a bounded conductor.

Inside the larger level use \eqref{eq:tubestretch}. In that exponent replace $\lambda$ by $N$ in the oscillatory case, requiring $k\ge N$.
Keep $\lambda=\log N$ in the real case. Let $L$ be the maximum of this upper bound and $K$.
The two regions cover the manifold, so the final velocity satisfies
\begin{equation}\label{eq:globalstretch}
 \sup\|D\Phi_{\pm t}\|\le C e^{Lt},\qquad \Lambda(v)\le L.
\end{equation}
Only the prefactor can depend on the final radius and the choice of $k$ after $N$.
The least real part in the closed disk is
\[
 m_*=\frac{\log N+\tfrac12\log\mu-r_0}{T}.
\]
For fixed $T,K$ we have $L\to\infty$ and $m_*/L\to1$.
Choose $N$ so large that the root count holds and
\begin{equation}\label{eq:gap}
 L>3A,\qquad m_*>\max\{A,(1-\eps/12)L,(1-s)L,4K\}.
\end{equation}
Now take $d$ small and, if needed, $k\ge\max(N,1/d)$.
The estimates above are uniform in this last choice. This proves \eqref{eq:dist} and fixes the ideal mode and contour.
It remains to show that positive diffusion preserves growth.
\section{Diffusion in the physical energy space}\label{sec:forms}

An interior cutoff of a magnetic field need not have zero divergence.
We therefore construct the operator before imposing the divergence constraint.
In particular we keep the energy outside a conductor in the scalar product, even though no current flows there.

\subsection{The form domains}
We use complex one-forms, with the first argument of the scalar product linear.
Write $\delta$ for the codifferential. Use the form and norm
\[
 \mathcal E(B,C)=(\dd B,\dd C)+(\delta B,\delta C),\qquad
 \|B\|_V^2=\|B\|_{L^2}^2+\mathcal E(B,B).
\]
In Euclidean coordinates the two terms of the form are the curl and divergence pairings.
Write $H$ for the $L^2$ closure of the form domain $V$.
In the vacuum problem put
\begin{equation}\label{eq:vacspace}
 V=\{B\in H^1(\R^3):\curl B=0,\ \diver B=0
                     \text{ in }\R^3\setminus\overline\Omega\}.
\end{equation}
In free space take all of $H^1(\R^3)$. In both cases Plancherel gives $\mathcal E(B,B)=\|\nabla B\|_{L^2}^2$.
Thus $V$ is complete. In \eqref{eq:vacspace} all $L^2$ fields supported in $\overline\Omega$ belong to $H$ by interior approximation.
The global $H^1$ condition ensures matching traces. The exterior terms in $\mathcal E$ vanish, but those in the scalar product need not vanish.

For the two local walls take $H^1(\Omega)$ with zero normal or zero tangential trace, respectively.
We record why the form norm is equivalent to $H^1$ for either wall.
For smooth fields integration by parts gives
\[
 \mathcal E(B,B)-\|\nabla B\|_{L^2}^2
 =\re\int_{\partial\Omega}\big((B\cdot n)\overline{\diver B}
       -n\cdot((B\cdot\nabla)\overline B)\big)\,dS.
\]
For tangent $B$, tangential differentiation of $n\cdot\overline B=0$ bounds the integrand by $C|B|^2$.
For normal $B$ continue $n$ along normal segments. The normal derivatives cancel and the integrand becomes $(\diver n)|B|^2$.
For the parallel surfaces $\Sigma_r$ in a fixed small inner collar we have
\begin{equation}\label{eq:layer}
 \sup_r\|u\|_{L^2(\Sigma_r)}^2\le C\|u\|_{L^2(\Omega)}\|u\|_{H^1(\Omega)}.
\end{equation}
Indeed multiply by a cutoff at the far end and integrate the normal derivative of the squared modulus.
Use Cauchy--Schwarz and the bounded collar Jacobians. This absorbs the boundary term at the cost of an $L^2$ multiple.
For density, use a smooth orthonormal frame adapted to the boundary on each patch.
Reflect zero-trace components oddly and the others evenly in the normal coordinate. Even mollifiers preserve the parities.
A partition of unity gives approximation in $H^1$ with the trace condition intact.
This proves completeness and norm equivalence. Integration against the free trace components gives the other wall condition in weak form:
$n\times\curl B=0$ at the normal-zero wall and $\diver B=0$ at the tangential-zero wall.

On a closed manifold use all $H^1$ forms.
For Theorem~\ref{thm:any} take in every degree either the minimal or the maximal exterior derivative on $L^2$.
These mean respectively the graph closure on compactly supported interior test forms and the distributional derivative in the interior with $L^2$ output.
They define complexes. For the closure apply $\dd$ to a graph approximating sequence and use $\dd^2=0$.
For the maximal choice use the distributional identity directly.
In successive degrees put $\delta=\dd^*$ and $V=D(\dd)\cap D(\delta)$.
This gives the relative realization for the minimal choice and the absolute realization for the maximal choice.
The intersection contains the interior test forms and is complete by closedness. No orientation is necessary.

\subsection{Interior estimates}
On each fixed compact interior set the form norm controls $H^1$.
For smooth fields of compact support, the Hodge Laplacian $\dd\delta+\delta\dd$ equals $\nabla^*\nabla$ plus a smooth curvature endomorphism.
Indeed in a normal frame the two products of exterior multiplication and contraction sum to the scalar second derivative term.
The remaining mixed derivatives occur in commutators of covariant derivatives, hence give curvature.
Integration by parts proves the estimate, and on a closed manifold gives global norm equivalence.

For a general form-domain field localize to a relatively compact chart by a smooth cutoff.
The product rules control both first-order operators on the product. Mollify its components with a kernel $\rho_h$.
For a term $a\partial_i$ the commutator with convolution has kernel
\[
 (a(x)-a(y))\partial_i\rho_h(x-y)+(\partial_i a)(y)\rho_h(x-y).
\]
Its $L^2$ operator norm is uniformly bounded by the $L^1$ bounds for $|x|\,|\nabla\rho_h|$ and $\rho_h$, times a coefficient bound.
The smooth estimate now gives a uniform $H^1$ bound. Weak compactness gives the assertion.
Conversely, $H^1$ fields of fixed compact interior support belong to $V$ by smooth approximation.

If $\mathcal E(B,C)=(f,C)$ for all $C\in V$, with $f\in H$, then $B$ is locally $H^2$ in the interior.
Testing on compactly supported forms gives the Hodge Laplacian there. Its second-order part in coordinates is $-g^{ij}\partial_i\partial_j$ on each component.
Moving the lower orders to the right and writing the principal part in divergence form gives locally $L^2$ data by the $H^1$ estimate.
Apply scalar interior regularity \cite[Chapter 4, Theorem 4.27]{Hunter} on smaller balls and use a finite cover on compact sets.
In particular the estimate is global on a closed manifold.

\subsection{Exact norms for real orders}\label{sec:scale}
We will differentiate a transport estimate at time zero. For this purpose an unspecified norm equivalence factor is not enough.
Write $j:V\to H$ for inclusion. The positive contraction $T_0=jj^*$ has zero kernel since $V$ is dense.
The map $j^*x\mapsto T_0^{1/2}x$ is isometric, since both squared norms equal $(T_0x,x)$.
Both ranges are dense by injectivity of $j$ and $T_0$. Denote the unitary extension by $U$.
Then $j=T_0^{1/2}U$, first on the range of $j^*$ and then everywhere.
By the spectral theorem, with
\[
 J=T_0^{-1},\qquad \mathcal A=J-1,
\]
we have $V=D(J^{1/2})$ with norm exactly $\|J^{1/2}B\|_H$.
The nonnegative self-adjoint operator $\mathcal A$ represents $\mathcal E$.
Indeed $\mathcal E(B,C)=(f,C)$ for all $C\in V$ is equivalent to $B=j^*(f+jB)$ in $V$, or $jB=T_0(f+jB)$ in $H$.

Let $V_r$ have norm $\|B\|_r=\|J^{r/2}B\|_H$, using the power domain for $r\ge0$ and completion for $r<0$.
Thus $V_0=H$, $V_1=V$. The pivot pairing identifies the dual of $V_r$ with $V_{-r}$.
To see this, insert opposite powers in the scalar product and take suprema on bounded spectral intervals, then increase the intervals.

Here is the interpolation rule we use. Suppose a linear map $Q$ has consistent bounds $M_i$ from order $a_i$ to order $b_i$, $i=0,1$, on two such scales.
Write $J'$ for the target operator defining the scale, and let $a(z),b(z)$ interpolate the endpoints affinely.
For unit vectors $x,y$ with bounded spectral support apply the strip estimate to
\[
 \big(QJ^{-a(z)/2}x,(J')^{b(\bar z)/2}y\big).
\]
This function is bounded and holomorphic on the open strip, continuous up to its boundary, by spectral truncation.
The edge bounds are $M_i$ by duality and the unitarity of imaginary powers.
Divide by $M_0^{1-z}M_1^z$ and multiply by $\exp(\epsilon(z^2-1))$ for $\epsilon>0$.
The maximum principle on growing rectangles, then $\epsilon\downarrow0$, gives the bound $M_0^{1-\theta}M_1^\theta$ at $0<\theta<1$.
Use positive upper bounds and take limits if necessary. Taking the supremum over $y$ and completing in $x$ proves the rule.

On closed manifolds we write $H^r$ for these scale spaces.
For $|r|\le1$ they agree up to norm equivalence with chart Sobolev spaces.
Indeed apply the rule to localization by a finite smooth partition and to assembly with auxiliary cutoffs equal to one on each support.
The endpoint estimates at zero and one follow by change of variables and differentiation. Apply the same estimates to adjoints for negative orders.
The same reasoning transfers compactly supported interior cutoffs between $V_r$ and a closed manifold with matching metric, in either direction.
In particular the norms are equivalent for fields in a fixed compact interior patch, by choosing cutoffs equal to one there.

On a closed manifold $D(J)=H^2$ in chart notation, with equivalent norms by the interior estimates and the differential expression.
The inclusion $H^1\to L^2$ is compact by a finite cover and Rellich compactness \cite[Chapter 3, Theorem 3.49]{Hunter}.
Thus $J^{-1}$ is compact and has an orthonormal eigenbasis in each degree.
The eigenforms are smooth. Once local $H^{k+1}$ holds, differentiate the equation $k$ times on smaller patches.
Commutators involve at most $k+1$ derivatives. The same interior estimate gives $H^{k+2}$, and Sobolev embedding gives smoothness.
On smooth forms $\dd^2=\delta^2=0$ gives commutation of $\dd,\delta$ with $J$ between degrees.
On each eigenspace the form identity bounds both first derivatives by the square root of the $J$ eigenvalue.
Orthogonality and completion therefore bound $\dd,\delta$ from order $r$ to $r-1$ for every real $r$.
For general first-order operators we will also use the bound from $-s$ to $-1-s$.
Interpolate the formal adjoint bounds from one to zero and two to one, then dualize.
If the coefficients tend smoothly to zero these operator bounds tend to zero as well.
\subsection{The induction operator}
Let $w$ be any allowed velocity. In Theorem~\ref{thm:any} we use only $w=v$ of compact interior support.
Writing $w^\flat$ for the metric dual, put
\[
 K_w B=\delta(w^\flat\wedge B),\qquad
 G_{\eta,w}=K_w-\eta\mathcal A,\qquad D(G_{\eta,w})=D(\mathcal A).
\]
In Euclidean coordinates this induction term is $\curl(w\times B)$, extended by zero in vacuum.
No slip gives the product zero trace. Its first derivative therefore has no surface term.
Our estimates on the support of $w$ give boundedness $K_w:V\to H$.
On the other hand
\[
 (K_w B,C)=(w^\flat\wedge B,\dd C),\qquad C\in V.
\]
Rellich compactness on the bounded conductor or on interior patches covering the support of $w$ now gives compactness $V\to V_{-1}$.
In free space this uses the support of each individual $w$, not a common support.

Fix $\eta>0$. The form $\eta\mathcal E(B,C)-(K_w B,C)$ is continuous on $V$.
Its real part on the diagonal is bounded below by $(\eta/2)\|B\|_V^2-C_{\eta,w}\|B\|_H^2$ by Young's inequality.
Add a sufficiently large positive multiple of the pivot inner product to make it coercive.
The associated operator is $-G_{\eta,w}$ plus this shift, since $K_w B\in H$ for $B\in V$.
The form generation theorem \cite[Section 4]{AE} applies with the dense continuous inclusion $j$.
Removing the shift gives an analytic semigroup $S_{\eta,w}$ on $H$.

\begin{lemma}\label{lem:meromorphic}
For $\re z>0$ the operator $z-G_{\eta,w}$ is Fredholm of index zero.
Its inverse is meromorphic with finite-rank principal parts. Each singular point is an eigenvalue.
\end{lemma}
\begin{proof}
Write $Q(z)=(z+\eta\mathcal A)^{-1}:V_{-1}\to V$.
The spectral theorem bounds its norm by $\sup_{x\ge0}(1+x)/|z+\eta x|$.
It is holomorphic by the resolvent identity and a local Neumann series.
On $V$ put $C(z)=Q(z)K_w$. This is compact and holomorphic, even when $Q(z)$ is not compact.

At any $z_0$ project orthogonally onto a finite-dimensional space $E\subset V$ so that the projection $P$ satisfies $\|(1-P)C(z_0)\|<1/3$.
Use the span of a finite $1/4$-net for the image of the unit ball.
On a small disk this norm stays below $1/2$, so $D=1-(1-P)C$ has a holomorphic inverse.
We have
\[
 1-C=(1-PCD^{-1})D,\qquad
 1-PCD^{-1}=\begin{pmatrix}F&Y\\0&1\end{pmatrix}
 \quad\text{on }E\oplus E^\perp.
\]
The kernel dimension is $\dim\ker F$. The range of the matrix consists of $(x,y)$ with $x-Yy\in\operatorname{ran}F$.
It is closed with codimension $\dim\ker F$.
Unless $\det F$ vanishes identically, its zeros are isolated and the adjugate formula gives a meromorphic inverse.
Every negative Laurent coefficient is a finite sum of maps factoring through $E$, even after multiplication by holomorphic factors.

The interior of the singular set is relatively closed: at a limit point the local determinant vanishes on an open subset, hence on its disk.
For large positive real $z$ the form of $z-G_{\eta,w}$ is coercive and the kernel is zero.
Thus the index calculation and connectedness exclude an open singular set.
The inverse between the form spaces is $(1-C)^{-1}Q$.
For data $f\in H$ the form equation gives $\eta\mathcal A B=f-zB+K_w B\in H$, so $B\in D(\mathcal A)$.
This applies also to every form null vector. The operator range is the intersection of the form range with $H$.
Since $H$ is dense in $V_{-1}$, it maps onto the finite-dimensional quotient by that range.
This proves the index assertion on $H$. A null vector $B$ at $z_0$ satisfies $(z-G_{\eta,w})^{-1}B=B/(z-z_0)$ nearby, so no singularity disappears.
\end{proof}

\subsection{The solenoidal space}\label{sec:physical}
Let $H_\sigma$ be the subspace of $H$ orthogonal to gradients.
On a closed manifold take smooth gradients. In free space and vacuum use gradients on $\R^3$ of finite energy, testing in ambient $L^2$.
At a normal-zero wall use gradients from $H^1(\Omega)$, and at a tangential-zero wall from $H^1_0(\Omega)$.
For a general manifold use the range of the chosen degree-zero differential.

For $B\in V$ let $g$ be the orthogonal projection onto the closed span of these gradients.
We claim $g\in V$, $\dd g=0$ and $\delta g=\delta B$.
In the two complexes, the gradient closure lies in $\ker\dd$ by closedness and $B-g\in\ker\delta$ by the definition of adjoint.
This also works on the closed manifold by smooth approximation.
In Euclidean space the projection has Fourier symbol $\xi\otimes\xi/|\xi|^2$.
Indeed gradients are longitudinal, and cutting frequencies away from zero and infinity approximates any longitudinal field by gradients.
This projection preserves $H^1$ and the full divergence. In particular it preserves \eqref{eq:vacspace}.

At the local walls the projection is $g=\nabla u$ where
\[
 \int_\Omega\nabla u\cdot\nabla\bar q
 =\int_\Omega B\cdot\nabla\bar q=-\int_\Omega(\diver B)\bar q
\]
for $u,q$ in the indicated scalar space. The last equality uses either $B\cdot n=0$ or the zero trace of $q$.
In the former case take mean zero on each component. Hilbert space representation in the gradient norm gives existence.
The Poincar\'e bound follows from compactness: otherwise a sequence of unit $L^2$ norm with vanishing gradients converges along a subsequence to a constant on each component.
The mean or trace condition makes that constant zero.

For clarity we give the needed boundary regularity argument. Flatten a boundary patch to a half-ball.
For tests away from the curved sides the equation takes the form $\int a\nabla u\cdot\nabla\bar q=\int f\bar q$ with $a$ smooth symmetric uniformly positive and $f\in L^2$.
For a tangential translation $\tau_h$ set $D_h=(\tau_h-1)/h$.
Use $q=-D_{-h}(\chi^2 D_h u)$, where $\chi$ is real, supported away from the curved sides and one on a smaller patch.
Subtract a constant in the Neumann problem if needed. The translations preserve the flat face and any zero trace there.
Summation by parts gives the left side
\[
 \int\big((\tau_h a)\nabla D_h u+(D_h a)\nabla u\big)\cdot
 \big(\chi^2\nabla D_h\bar u+2\chi\nabla\chi D_h\bar u\big).
\]
Put $X=\|\chi\nabla D_h u\|_{L^2}$ and $Y=\|u\|_{H^1}+\|f\|_{L^2}$ on the patch.
Integrating along segments bounds the local $L^2$ norm of $D_h u$ by the tangential derivative norm on the larger patch.
The real left side is at least $cX^2-CY(X+Y)$.
The same translation estimate on $\chi^2D_h u$ bounds the original test norm by $C(X+Y)$, hence $X\le C'Y$.
Weak limits give all second derivatives involving a tangential direction in $L^2$.
The equation now gives $a_{33}\partial_3^2 u\in L^2$, completing the $H^2$ estimate.
Integration by parts gives the zero normal derivative for the Neumann solution.
For the Dirichlet solution differentiate the zero trace tangentially, or pass to the limit on parallel slices of $u$ and its first derivatives.
Thus $g$ has the required trace and the claim follows.

For $(z-G_{\eta,w})B=F\in H_\sigma$ test against $g$.
Since $(K_w B,g)=0$, we obtain
\begin{equation}\label{eq:gradtest}
 (\re z)\|g\|_H^2+\eta\|\delta B\|_{L^2}^2=0.
\end{equation}
Hence every right half-plane eigenvector is solenoidal, and the resolvent there preserves $H_\sigma$ wherever it exists.
This also gives semigroup invariance. For $x\in H_\sigma$, $y\perp H_\sigma$, the Laplace transform of $(S_{\eta,w}(t)x,y)$ vanishes for large real $z$.
Indeed integration of the semigroup derivative gives the resolvent on domain data, then on $H$ by density and the shifted exponential bound.
For a large integer $m$, substitute $r=e^{-t}$ at $z=m,m+1,\ldots$.
The integrable function $r^{m-1}(S_{\eta,w}(-\log r)x,y)$ has all moments zero on $[0,1]$.
Polynomial density and continuity for $r>0$ give the assertion.
On solenoidal inputs, expanding $-\nabla^j(w_j B_i-w_i B_j)$ gives the metric dual of $-[w,B]$ in the interior.

\subsection{Faraday's law in the vacuum problem}
We show that the form retains the global circulation conditions, even if the conductor has handles.
Use permeability one and neglect displacement current. At positive time let $f=\partial_t B$ for a solenoidal solution.
Analyticity gives $B\in D(\mathcal A)$ and $f\in H_\sigma$. Thus $\curl f=0$ outside by closure, and $\diver f=0$ globally.
Put $e=\eta\curl B-w\times B$ in $\Omega$.
The form equation is
\begin{equation}\label{eq:faraday}
 (f,C)_{\R^3}=-(e,\curl C)_\Omega\qquad(C\in V).
\end{equation}
This is equivalent to existence of $E\in L^2(\R^3)$ equal to $e$ inside with $\curl E=-f$ globally.
Such an $E$ gives \eqref{eq:faraday} by $H^1$ approximation on all space and the exterior curl condition on $C$.

For the converse use the Hermitian Fourier multiplier $Q$ with symbol $\mathrm i\xi\times/|\xi|^2$.
On divergence-free inputs in its domain $\curl Q$ is the identity.
First $Qf\in L^2$. Indeed $g=\curl f$ is a compactly supported distribution, so $\widehat g$ is smooth near zero by testing against a cutoff times the exponential.
Since $\xi\cdot\widehat g=0$, taking limits along rays shows $\widehat g(0)=0$.
Thus $|\widehat g|=O(|\xi|)$ and $|\widehat f|=O(1)$ almost everywhere near zero by transversality.
Now $|\xi|^{-1}$ is locally square integrable in dimension three. At high frequencies the multiplier is bounded.

Set $E_0=-Qf$. Let $j\in L^2(\Omega)$ be orthogonal to all gradients of $H^1(\Omega)$ functions.
Its zero extension $j_0$ is divergence-free and belongs to $L^1\cap L^2$.
Then $C=Qj_0\in H^1$ by boundedness of $\widehat j_0$ near zero and of the differentiated multiplier everywhere.
We have $\curl C=j_0$, $\diver C=0$, so $C\in V$.
Equation \eqref{eq:faraday} gives
\[
 (e,j)_\Omega=-(f,Qj_0)_{\R^3}=(E_0,j_0)_{\R^3}.
\]
The gradient range is closed by the componentwise Poincar\'e estimate.
Thus $e-E_0=\nabla\varphi$ inside for some $\varphi\in H^1(\Omega)$.
Reflection in boundary charts and a partition of unity give a compactly supported $H^1$ extension $\widetilde\varphi$.
Then $E=E_0+\nabla\widetilde\varphi$ has the asserted properties.
The proof never requires a single-valued exterior magnetic potential.

For example, take a solid torus of revolution disjoint from its axis and let $j=\nabla\theta$ for the azimuthal angle.
This smooth field has zero curl and divergence and is tangent to the boundary.
It is orthogonal to single-valued gradients, but it also pairs to zero with every curl of a compactly supported interior test field.
Testing only with such curls misses this current. In contrast, $C=Qj_0$ gives $(j,\curl C)_\Omega=\|j\|_{L^2(\Omega)}^2>0$.
\section{Keeping the field in the interior}\label{sec:localization}

Suppose a sequence of fields nearly solves the eigenvalue equation as diffusion vanishes.
We need a lower bound for the part that survives an interior cutoff, measured in order $-s$.
The main issue is the small velocity outside the support of the limiting flow.
It vanishes at the wall, but its derivative need not vanish there.

\begin{lemma}[Truncation at the wall]\label{lem:truncate}
In each bounded model let $T_M$ multiply by a matrix $M\in C^1(\overline\Omega)$ inside and give zero output outside.
Then
\[
 \|T_M\|_{V_r\to V_r}\le C_r\|M\|_{C^1},\qquad |r|<1/2.
\]
\end{lemma}
\begin{proof}
Direct interpolation with order one fails in vacuum.
For the unit ball take the gradient of a smooth function equal to $1/|x|$ for $|x|\ge1/2$ and constant near zero.
It belongs to $V$, but truncation gives a jump at the sphere.

Normalize $\|M\|_{C^1}=1$. Let $P_k$ be the spectral projection of $\sqrt J$ on $[2^k,2^{k+1})$, $k\ge0$.
We show
\begin{equation}\label{eq:bands}
 \|P_l T_M P_k\|_{H\to H}\le C2^{-|l-k|/2}.
\end{equation}
First take $l\ge k$ and $f=P_k f$.
Then $\|f\|_{H^1(\Omega)}\le C2^k\|f\|_H$.
By \eqref{eq:layer} its $L^2$ norm within distance $h$ of the boundary is at most $C(h2^k)^{1/2}\|f\|_H$.
Take $h=c2^{-l}$ with fixed small $c>0$.
Cut $T_Mf$ smoothly to zero within $h/2$ of the wall, leaving it unchanged beyond $h$.
The result $g$ belongs to $V$ and satisfies
\[
 \|T_Mf-g\|_H\le C(h2^k)^{1/2}\|f\|_H,\qquad
 \|g\|_1\le C\big(2^k+h^{-1}(h2^k)^{1/2}\big)\|f\|_H.
\]
Use $\|P_lg\|_H\le2^{-l}\|g\|_1$. This gives \eqref{eq:bands}.
For $l<k$ take adjoints. The $H$ adjoint is the same truncation with conjugate transpose matrix, since its output belongs to $H$.
Multiply \eqref{eq:bands} by $2^{r(l-k)}$.
The resulting majorant is summable in $l-k$ for $|r|<1/2$.
The triangle inequality for translates in $\ell^2$ proves the estimate on finite band sums. Spectral truncation gives the result.
\end{proof}

\subsection{The comparison manifold}
For the rest of the proof, convergence $w_j\to v$ means convergence in every smooth norm, uniform over the whole space in $\R^3$.
In Theorem~\ref{thm:any} take $w_j=v$.
Let $M_c$ be the closed oriented comparison manifold used for \eqref{eq:globalstretch}.
In the closed setting it is the original manifold. Otherwise choose a smooth compact interior cutoff $\chi$ equal to one near $\supp v$.
Take its support inside the region of common metric, in the single chart for Theorem~\ref{thm:any}.
Take $\chi=1$ in the closed setting. Extend $w_j$ to a field $W_j$ on $M_c$ by multiplying by a larger interior cutoff equal to one near $\supp\chi$.
In the closed setting set $W_j=w_j$.
Then $W_j\to v$ smoothly on $M_c$, where $v$ also denotes the extended field.
We do not require the extensions $W_j$ to preserve volume.

\begin{lemma}[Interior retention]\label{lem:retention}
Suppose $\eta_j\downarrow0$, $z_j\to z$ with $\re z>0$, and $B_j\in D(\mathcal A)\cap H_\sigma$ satisfy
\[
 \|B_j\|_{-s}=1,\qquad F_j=(z_j-G_{\eta_j,w_j})B_j\longrightarrow0\quad\text{in }V_{-s}.
\]
Write $b_j=\chi B_j$ on $M_c$ and $\mathcal A_c$ for its Hodge Laplacian.
Then $b_j\in H^2$ and
\begin{align}
 0&<\liminf_j\|b_j\|_{H^{-s}}\le\sup_j\|b_j\|_{H^{-s}}<\infty,\label{eq:retained}\\
 \eta_j\|b_j\|_{H^1}&\longrightarrow0,\qquad
 z_j b_j+[W_j,b_j]+\eta_j\mathcal A_c b_j\longrightarrow0\quad\text{in }H^{-s}.\label{eq:near}
\end{align}
Moreover $\kappa\diver b_j=0$ and every weak $H^{-s}$ limit is solenoidal and solves $L_v b=zb$.
\end{lemma}

\begin{proof}
First suppose only that $\|B_j\|_{-s}$ and $\|F_j\|_{-s}$ are bounded.
Take the real part of the equation paired with $B_j$ in $H$.
The transport integral vanishes by volume preservation and the boundary or support condition.
Stretching costs at most $\|\nabla w_j\|_\infty\|B_j\|_H^2$.
Suppress indices. For $\eta\le1$ this gives
\begin{equation}\label{eq:smallenergy}
 \eta\|B\|_1^2\le C\|B\|_H^2+\|F\|_{-s}\|B\|_s
 \le C'\|B\|_1^{2s/(1+s)}.
\end{equation}
The last inequality interpolates between $-s$ and one, first at zero and then at $s$, by H\"older's inequality in the spectral measure.
Thus $\|B\|_1\le C\eta^{-(1+s)/2}$, so $\eta\|B\|_1\to0$.

Interior regularity gives $b_j\in H^2$. In the original space $\chi B_j\in D(\mathcal A)$ by interior integration by parts.
On the common patch the operator is the local Hodge Laplacian. The residual on the right in \eqref{eq:near} is
\begin{equation}\label{eq:cuterror}
 \chi F_j+(w_j\chi)B_j+\eta_j[\mathcal A,\chi]B_j,
\end{equation}
where $w_j\chi$ is the directional derivative.
The second coefficient tends to zero in $C^1$ with fixed interior support.
The last commutator is first order there, so its term tends to zero in $L^2$ by \eqref{eq:smallenergy}.
Interior transfer from Section~\ref{sec:scale} proves \eqref{eq:near} and the upper bound in \eqref{eq:retained}.
We have $\kappa\diver b_j=0$ since $\chi=1$ near $\supp v$.
Every weak limit solves the ideal equation by testing against smooth fields in \eqref{eq:near}.
Off $\supp v$ this equation reads $zb=0$, so $b$ vanishes there. Near $\supp v$ the cutoff leaves divergence unchanged.
This proves the limit assertion.

It remains to prove the lower bound. On a closed manifold it is immediate.
For the Euclidean models put $D=w_j-v$ and let $U_t$ transport each component by composition with the time $-t$ flow of $D$.
It acts as the identity in vacuum. It maps $V$ onto itself since the wall is fixed pointwise, traces agree across the interface and the exterior is unchanged.
Volume preservation gives isometry in $L^2$. Applying the same argument to the inverse and using density gives unitarity on $H$.

We need a bound with prefactor one:
\begin{equation}\label{eq:prefactor}
 \|U_t f\|_1\le\exp(C\|\nabla D\|_\infty|t|)\|f\|_1.
\end{equation}
At a transported point the derivative matrix of $U_t f$ equals $\nabla f$ at the starting point times the inverse flow derivative.
Its derivative along the trajectory is minus that product times $\nabla D$ at the transported point.
Curl and divergence are fixed linear combinations of the entries.
Changing variables along the flow and differentiating the squares bounds the absolute energy derivative by
$C\|\nabla D\|_\infty\|\nabla U_t f\|_{L^2}^2$.
The chain rule holds for $H^1$ fields by approximation and the matrices are bounded on bounded time intervals.
The form norm controls this gradient. Gronwall's inequality gives \eqref{eq:prefactor}.
Exact interpolation and duality using $U_{-t}$ give the same estimate at order $-s$.
For $f\in V$ the derivative at zero in $H$ is $Q_D f=-D\cdot\nabla f$ inside and zero outside.
Indeed integrate along the flow for ordinary smooth $H^1$ approximants in the conductor and use the $L^2$ isometry to pass to the limit.
Differentiating the squared negative norm from the right now gives
\[
 \re(Q_D f,f)_{-s}\le C\|\nabla D\|_\infty\|f\|_{-s}^2.
\]

Put $H_j=(1-\chi)B_j\in D(\mathcal A)$.
Multiply the already expanded equation for the solenoidal $B_j$, rather than assuming $H_j$ solenoidal. This gives
\begin{align*}
 (z_j-Q_D+\eta_j\mathcal A)H_j-(H_j\cdot\nabla)D
  &=(1-\chi)F_j-(w_j\chi)B_j\\
  &\quad-\eta_j[\mathcal A,\chi]B_j.
\end{align*}
The right side tends to zero in $V_{-s}$ by the same estimates as for \eqref{eq:cuterror}.
Lemma~\ref{lem:truncate} bounds the stretching term by $C\|D\|_{C^2}\|H_j\|_{-s}$ there.
In free space this multiplier estimate follows directly by interpolation and duality.
Take the real part of the order $-s$ pairing with $H_j$. Positivity of $\mathcal A$ in its spectral scale gives
\[
 (\re z_j-C\|D\|_{C^2})\|H_j\|_{-s}^2\le o(1)\|H_j\|_{-s}.
\]
Thus $\|H_j\|_{-s}\to0$. On a general manifold with $w_j=v$ only $z_j+\eta_j\mathcal A$ remains on the left of the exterior equation, with the same conclusion.
Hence $\|\chi B_j\|_{-s}\to1$ in the physical scale. Interior transfer gives the lower bound in \eqref{eq:retained}.
\end{proof}
\section{The uniform contour estimate}\label{sec:escape}

We now work on the closed comparison manifold $M_c$.
Use the exact norms of Section~\ref{sec:scale}, with $J=1+\mathcal A_c$ in each degree.
In this section write $\|\cdot\|_r$ for the $H^r$ norm and $\|\cdot\|$ for the $L^2$ norm.
Let $P_t$ denote pushforward of vector fields by $\Phi_t$, the flow of $v$.

Lemma~\ref{lem:retention} does not exclude a sequence that tends weakly to zero.
We show that such a sequence must grow at two incompatible rates under $P_t$.
The approximate equation gives the faster rate. For the slower rate we use two scalar transports, one across the streamlines and one along them.

\subsection{A lower bound after a fixed time}
We first give an energy estimate for the diffusion after a change of coordinates.
Let $D$ be a smooth second-order operator with uniformly positive scalar principal symbol on the closed manifold.
The constants below can be taken uniform for a family with common ellipticity and smooth coefficient bounds.
We claim that for $u\in H^2$,
\begin{equation}\label{eq:conjugate}
 \re(Du,J^{-s}u)\ge -C\|u\|_{-s}^2.
\end{equation}
For smooth $y$ we first prove
\begin{equation}\label{eq:twoforms}
 \re(Dy,y)\ge c\|\nabla y\|^2-C\|y\|^2,\qquad
 \re(DJy,y)\ge -C\|y\|_1^2.
\end{equation}
Writing the principal part in divergence form and absorbing the first-order terms gives the first bound.
For the second, write $J=\nabla^*\nabla+V_0$ with $V_0$ of order zero.
One integration by parts bounds $|(DV_0y,y)|$ by $C\|y\|_1^2$.
For the rest write
\[
 (\nabla y,\nabla D^*y)=(\nabla y,\widetilde D\nabla y)+(\nabla y,Ey).
\]
Here $\widetilde D$ acts on covariant derivatives, with the principal symbol of $D^*$ in divergence form and the induced connection.
The third-order symbols cancel, so $E$ has order at most two.
The first inequality for $\widetilde D$ gives a positive multiple of $\|\nabla^2y\|^2$.
This absorbs the Hessian term in $C\|\nabla y\|(\|\nabla^2y\|+\|y\|_1)$ and proves \eqref{eq:twoforms}.

For smooth $u$ and $\lambda>0$ put $y=(J+\lambda)^{-1}u$, smooth by interior regularity.
Adding the bounds in \eqref{eq:twoforms} with weights $\lambda$ and one gives
\[
 \re(Du,(J+\lambda)^{-1}u)\ge -C(\|y\|_1^2+\lambda\|y\|^2)
 =-C(u,(J+\lambda)^{-1}u).
\]
Integrate against $\lambda^{-s}\,d\lambda$.
The scalar integral of $\lambda^{-s}/(x+\lambda)$ is a fixed positive multiple of $x^{-s}$ by scaling.
For $x\ge1$ the majorant $\lambda^{-s}/(1+\lambda)$ is integrable.
The spectral theorem gives \eqref{eq:conjugate}, first for smooth fields and then by $H^2$ approximation.

Take the sequence of Lemma~\ref{lem:retention}. Denote the residual in \eqref{eq:near} by $f_j$ and push by the flow of $W_j$, writing $U(t)=P_{j,t}b_j$.
Fix $T_0>0$. The flows and their inverses converge smoothly on $[0,T_0]$ by their variational equations and compactness.
The push has generator $-[W_j,\cdot]$ and commutes with that generator. Thus
\[
 U'=z_j U+\eta_j D U-P_{j,t} f_j,\qquad D=P_{j,t}\mathcal A_c P_{j,t}^{-1}.
\]
The derivative exists in $H^1$ by the flow formula and $H^2$ approximation.
The fiber matrices cancel in the principal symbol of $D$ because the symbol is scalar.
The change of covectors is uniformly invertible on this time interval, so \eqref{eq:conjugate} holds uniformly.
The pushes are uniformly bounded on $H^{-s}$ by the adjoint chain rule and interpolation.
In particular $U$ is bounded there. Differentiating gives
\[
 \frac{d}{dt}\|U\|_{-s}^2\ge 2\re z_j\|U\|_{-s}^2-o_{T_0}(1),
\]
where the error is bounded by $C_{T_0}(\eta_j+\|f_j\|_{-s})$.
Multiply by $e^{-2t\re z_j}$, integrate and take square roots.

To replace $P_{j,t}$ by $P_t$ we need a norm bound, not convergence of the difference in operator norm.
Write $P_{j,t}=F_*P_t$ where $F$ is the time $t$ map of $W_j$ composed with $\Phi_{-t}$.
These maps tend smoothly to the identity uniformly on the fixed interval.
The $L^2$ adjoint of $F_*$ sends $a$ to $\operatorname{Jac}(F)DF^*(a\circ F)$, with metric adjoint $DF^*$.
Change variables in its squared norms at orders zero and one.
In fixed charts these are quadratic forms in $a$ and its first derivatives, with coefficients converging uniformly to the original ones by $C^2$ convergence.
A finite partition and norm equivalence at order one bound the differences by $o(1)$ times the original squared norms.
Exact interpolation and duality give $\|F_*\|_{-s\to-s}\le1+o(1)$.
We conclude that
\begin{equation}\label{eq:fixedlower}
 \|P_t b_j\|_{-s}\ge e^{t\re z_j}\|b_j\|_{-s}-o_{T_0}(1),\qquad 0\le t\le T_0.
\end{equation}

\subsection{Transport across and along the streamlines}
Suppose $b_j\rightharpoonup0$ in $H^{-s}$. We prove
\begin{equation}\label{eq:core}
 \limsup_j\|P_n(\kappa b_j)\|_{-s}\le C e^{(1-s)Ln},\qquad n=0,1,\ldots,
\end{equation}
with $C$ independent of $n$. Recall that $\kappa$ is invariant and $v$ is nonzero on its support.
Put $c_j=\kappa b_j$. Compactness gives $b_j\to0$ in $H^{-1-s}$.
Indeed each bounded spectral interval has finite rank and the high-frequency tail gains the inverse square root of the spectral cutoff.
Then
\[
 \diver c_j\longrightarrow0,\qquad [v,c_j]\longrightarrow0\quad\text{in }H^{-1-s}.
\]
The divergence is $\dd\kappa(b_j)$ by Lemma~\ref{lem:retention}. Invariance gives $[v,c_j]=\kappa[v,b_j]$.
In \eqref{eq:near} the change $W_j-v$ has bracket norm tending to zero from $H^{-s}$ to $H^{-1-s}$ by Section~\ref{sec:scale}.
The diffusion term tends to zero in $H^{-1}$ and $z_jb_j$ tends to zero in $H^{-1-s}$.

Use the volume form $\nu$ to encode the transverse field by a one-form:
\[
 \beta_j=\iota_{c_j}\nu,\qquad \alpha_j=\iota_v\beta_j.
\]
Cartan's identity and preservation of $\nu$ give
\[
 \dd\alpha_j=\iota_{[v,c_j]}\nu-\iota_v((\diver c_j)\nu)\longrightarrow0\quad\text{in }H^{-1-s}.
\]
Thus the transverse information is, up to a small error, the differential of a scalar.
Indeed the identity $J=1+\dd\delta+\delta\dd$ and commutation between degrees give
\[
 \alpha_j=\dd\phi_j+\delta J^{-1}\dd\alpha_j+J^{-1}\alpha_j,
 \qquad \phi_j=\delta J^{-1}\alpha_j.
\]
The potentials are bounded in $H^{1-s}$ by Section~\ref{sec:scale}.
The last two terms tend to zero in $H^{-s}$, the last by compactness. No period condition is needed.

For scalars write $S_t h=h\circ\Phi_{-t}$, distinct from the diffusive semigroup $S_{\eta,w}$.
Volume preservation gives unitarity at order zero and \eqref{eq:globalstretch} gives a bound $C e^{L|t|}$ at order one.
Thus $\|S_t\|_{r\to r}\le C e^{|r|L|t|}$ for $|r|\le1$ by interpolation and duality.
Since the flow preserves both $v$ and $\nu$, contraction of $P_t c_j$ gives $\Phi_{-t}^*\alpha_j$.
At each fixed $t$ the pullback of the error still tends to zero in $H^{-s}$.
The main term is $\dd(S_t\phi_j)$.

Decompose $P_t c_j=h_j(t)v+q_j(t)$ by orthogonal projection, with $q_j(t)$ perpendicular to $v$.
The supports stay in $\supp\kappa$. Near this compact set the map $q\mapsto\iota_v\iota_q\nu$ is invertible from $v^\perp$ to covectors annihilating $v$.
It is a rotation and a scaling by $|v|$ in orthonormal coordinates.
Extend the extraction maps smoothly by a fixed cutoff where $v\ne0$.
The scalar estimate at order $1-s$ yields
\[
 \limsup_j\|q_j(t)\|_{-s}\le C e^{(1-s)Lt},\qquad t\ge0.
\]
Only the discarded error used the norm of the full pullback at time $t$.

To bound the parallel part, keep each time at which the transverse part contributes to it.
Pushing $hv$ gives $(S_t h)v$. Let $Q$ extract the parallel coefficient after pushing one time unit. It is fixed and bounded on $H^{-s}$.
Iteration gives
\[
 h_j(n)=S_n h_j(0)+\sum_{k=0}^{n-1}S_{n-1-k}Qq_j(k).
\]
First fix $n$ and take the upper limit in $j$.
Each term in the sum costs at most $C\exp(sL(n-1-k)+(1-s)Lk)$.
Summing backwards from $k=n-1$ gives a geometric series with ratio $e^{-(1-2s)L}<1$.
The initial term costs at most $C e^{sLn}$. This proves \eqref{eq:core}.

\subsection{Transport outside the tube}
Recall the exterior estimate from Section~\ref{sec:gap}.
On the invariant neighborhood of $\supp(1-\kappa)$ the derivative bound $e^{Kt}$ holds from every forward point.
The covariant Hessian of $\Phi_t$ satisfies the first variation equation with a forcing bounded by $C|D\Phi_t|^2$.
Indeed differentiate $\nabla_t X=\nabla_X v$ in a second initial direction.
Commuting derivatives gives curvature applied to the two variations and $v$.
The remaining terms are the Hessian of $v$ applied to the variations and $\nabla v$ applied to the flow Hessian.
Since the identity map has zero covariant Hessian, variation of constants bounds the latter flow derivative by
\[
 C\int_0^t e^{K(t-r)}e^{2Kr}\,dr\le (C/K)e^{2Kt}.
\]
Multiply the adjoint $D\Phi_t^*(a\circ\Phi_t)$ of $P_t$ by a fixed smooth cutoff equal to one near $\supp(1-\kappa)$ in this neighborhood.
The product rule and volume preservation give bounds $Ce^{Kt}$ on $L^2$ and $Ce^{2Kt}$ on $H^1$.
Interpolation and duality therefore give
\begin{equation}\label{eq:outside}
 \|P_t b\|_{-s}\le C e^{2Kt}\|b\|_{-s}
 \quad(t\ge0,\ \supp b\subset\supp(1-\kappa)).
\end{equation}

\subsection{The two possible weak limits}
Take $z_j\to z\in\mathcal D$ in Lemma~\ref{lem:retention}. Pass to a subsequence with $b_j\rightharpoonup b$ and $\|b_j\|_{-s}\to l>0$.
If $b=0$, use \eqref{eq:fixedlower}, \eqref{eq:core} and \eqref{eq:outside} at each fixed integer $n$.
They imply
\[
 l e^{n\re z}\le C e^{n\max\{(1-s)L,2K\}}.
\]
Only now let $n\to\infty$. This contradicts \eqref{eq:gap}.

Thus $b\ne0$. It satisfies $L_v b=zb$ and $\diver b=0$.
Differentiating against smooth tests gives $P_t b=e^{zt}b$.
Multiplication by $1-\kappa$ commutes with the push, so \eqref{eq:outside} forces $(1-\kappa)b=0$.
This argument applies to any such ideal solution in the disk, not just a limit.
For a generalized eigenfield the same conclusion follows after killing the exterior of its eigenfield.
Section~\ref{sec:tube} now gives $z=z_*$ and $b$ a multiple of $B_*$, and rules out any chain of length two.
In particular no nonzero limit is possible on $\Gamma$.

\begin{proposition}[Contour bound]\label{prop:contour}
For some finite $m$, relative $C^m$ neighborhood of $v$, $\eta_0>0$ and $C<\infty$, the resolvent $R(z)=(z-G_{\eta,w})^{-1}$ exists on $\Gamma$ and
\begin{equation}\label{eq:contour}
 \|R(z)F\|_{-s}\le C\|F\|_{-s}\qquad (F\in H_\sigma)
\end{equation}
in the physical scale, throughout that neighborhood and for $0<\eta<\eta_0$.
In Theorem~\ref{thm:any} take just $w=v$.
\end{proposition}
\begin{proof}
Otherwise take counterexamples with $m=j$, distance less than $1/j$ in $C^j$, $\eta_j<1/j$ and proposed bound $j$.
Pass to a subsequence with decreasing diffusivities and convergent contour points.
A failed inverse gives a solenoidal eigenvector by Lemma~\ref{lem:meromorphic} and \eqref{eq:gradtest}.
For a failed estimate divide the resolvent output by its order $-s$ norm.
In both cases we obtain the normalized sequence of Lemma~\ref{lem:retention}, contrary to the preceding exclusion on $\Gamma$.
\end{proof}
\section{One initial field for all small resistivities}\label{sec:seed}

Return to the physical scale $V_r$. A growing eigenvalue by itself says nothing about the growth of a prescribed seed.
We choose one seed whose spectral projection stays away from zero throughout the neighborhood in Proposition~\ref{prop:contour}.
We can shrink this neighborhood and decrease $\eta_0$ below.

\subsection{Approximating the ideal mode}
Use the product coordinates of constant volume density in the tube.
Extend the components of $B_*$ by zero transversely and convolve with a real smooth compactly supported approximate identity of radius $h$, periodic longitudinally.
Since the support stays away from the collar, the resulting $F_h$ are smooth solenoidal fields supported in a fixed interior tube for small $h$.
They satisfy
\begin{equation}\label{eq:mollify}
 F_h\to B_*,\qquad (z_*-L_v)F_h\to0\quad\text{in }V_{-s}.
\end{equation}
Indeed it suffices by interior transfer to prove convergence in the coordinate $H^{-s}$ norm.
Extend the smooth coefficients of the bracket to a larger flat torus. For a term $a\partial_l$ the commutator with convolution has Fourier matrix
\[
 \mathrm i\xi_l\widehat a(\zeta-\xi)\big[p(h\xi)-p(h\zeta)\big],
\]
where $p$ is the Schwartz multiplier of the unscaled mollifier.
If $|\zeta-\xi|\le|\xi|/2$, use the mean value theorem and boundedness of $|y|\nabla p(y)$ along the scaled segment.
The factor multiplying $\widehat a$ is bounded by $C|\zeta-\xi|$.
In the other case boundedness of $p$ gives the same estimate.
The ratio of Sobolev weights costs at most $C(1+|\zeta-\xi|)^s$.
Smoothness of $a$ gives a summable convolution majorant, so the commutators are uniformly bounded on $H^{-s}$.
They tend to zero on smooth inputs, hence on every input by density.
The multiplication terms follow from strong convergence of convolution and boundedness of smooth multiplication. This proves \eqref{eq:mollify}.

\subsection{A nonzero pairing}
Write $G=G_{\eta,w}$ and define
\[
 \Pi=\frac1{2\pi\mathrm i}\int_\Gamma R(z)\,dz.
\]
For smooth solenoidal interior data $F$ and $\zeta\notin\Gamma$ we have
\[
 R(z)F=\frac{F-R(z)(\zeta-G)F}{z-\zeta}.
\]
The residual is solenoidal. The induction term is a codifferential, and the interior Hodge Laplacian commutes with the codifferential on these data.
For $\zeta=z_*$ and $F=F_h$, integrate and use \eqref{eq:contour} to get
\begin{equation}\label{eq:project}
 \|\Pi F_h-F_h\|_{-s}\le
 \frac{|\Gamma| C}{2\pi\operatorname{dist}(z_*,\Gamma)}\|(z_*-G)F_h\|_{-s}.
\end{equation}
For the real construction use a real $B_*$ and put $H_h=F_h$.
For the oscillatory construction the conjugate root lies outside the disk since $\lambda=2\pi k$ and $r_0<1/4$.
With $\zeta=\overline{z_*}$ and $F=\overline{F_h}$ the free integral vanishes.
Thus the corresponding estimate bounds $\|\Pi\overline{F_h}\|_{-s}$ by a constant times the conjugate residual norm.
In this case put $H_h=F_h+\overline{F_h}$.

Choose a smooth interior test field $\psi$ in the tube with $\langle B_*,\psi\rangle\ne0$.
First fix $h$ sufficiently small using \eqref{eq:mollify} for the ideal residuals and the pairing with $F_h$.
Then make $\eta\mathcal A F_h+(L_v-L_w)F_h$ small in $H$ by decreasing $\eta_0$ and shrinking the neighborhood, controlling at least one derivative of $w$.
Do the same for conjugate data. By \eqref{eq:project} and duality we can thus ensure
\begin{equation}\label{eq:pair}
 |(\Pi H_h,\psi)|\ge\tfrac12|\langle B_*,\psi\rangle|>0.
\end{equation}
For the three bounded models take the worst constants and intersect the neighborhoods. Choose $h$ small enough for all three before fixing it.
Likewise use both complexes for Theorem~\ref{thm:any}, with $w=v$.
Normalize the nonzero real $H_h$ once in $H$ and call it $B_0$.
The norm of this compactly supported input does not depend on the wall.
The pairing gives $\|\Pi B_0\|_{-s}\ge c_0>0$. In particular the resolvent has a pole inside $\Gamma$, hence a solenoidal growing eigenmode.

\subsection{A lower bound at every time}
For $t\ge0$ we have
\[
 \Pi B_0=\frac1{2\pi\mathrm i}\int_\Gamma e^{-tz} R(z)S_{\eta,w}(t)B_0\,dz.
\]
Since $B_0\in D(G)$, we can differentiate under the integral sign.
The new integrand $-e^{-tz}S_{\eta,w}(t)B_0$ is entire, so the derivative vanishes.
Evaluate at zero. The evolution stays solenoidal, so the contour bound gives
\begin{equation}\label{eq:alltime}
 \|S_{\eta,w}(t)B_0\|_H\ge\|S_{\eta,w}(t)B_0\|_{-s}
 \ge\frac{2\pi c_0}{|\Gamma| C}\,e^{m_*t}.
\end{equation}
By \eqref{eq:gap} we can choose $a$ strictly between $\max\{A,(1-\eps)\Lambda(v)\}$ and $m_*$.
Every enclosed eigenvalue has real part greater than $a$.

\subsection{Multiplicity}
We prove that the enclosed spectral subspace has dimension one uniformly after a further reduction of the neighborhood and threshold.
First we give the operator details needed for this assertion.
Lemma~\ref{lem:meromorphic} and compactness give finitely many poles inside $\Gamma$ with finite-rank residues. Thus $\Pi$ has finite rank.
The identity $GR(z)=zR(z)-1$ permits integration in the graph norm and gives
\begin{equation}\label{eq:restricted}
 G\Pi=\frac1{2\pi\mathrm i}\int_\Gamma zR(z)\,dz.
\end{equation}
On $D(G)$ we have $G\Pi=\Pi G$.
Integrate $R(z)R(w')=(R(w')-R(z))/(z-w')$ on two nearby nested contours with $z$ on the outer one.
Integrating the first term in $z$ and the second in $w'$ gives $\Pi^2=\Pi$.
The range is therefore invariant.
On a generalized eigenvector at $\lambda$ the resolvent is the finite sum of $(G-\lambda)^j/(z-\lambda)^{j+1}$ applied to the vector, up to nilpotence.
Its integral acts as identity for $\lambda$ inside and as zero for $\lambda$ outside.
Applying this also to the finite-dimensional restriction to the range shows that the range is exactly the sum of the enclosed generalized eigenspaces.
They are solenoidal by induction along each chain using \eqref{eq:gradtest}.

If the assertion fails, choose a sequence as in the proof of Proposition~\ref{prop:contour} with spectral subspaces of dimension at least two.
Choose an invariant two-dimensional subspace and an order $-s$ orthonormal basis starting with an eigenvector, by finite-dimensional triangularization.
Write
\[
 G_j U_j=z_{1j}U_j,\qquad G_j V_j=z_{2j}V_j+c_j U_j.
\]
Both eigenvalues tend to $z_*$ by the closed-disk weak limit argument of Section~\ref{sec:escape} applied to eigenvectors.
Equations \eqref{eq:restricted} and \eqref{eq:contour} give a uniform bound on $|c_j|$.
Take a subsequence with $c_j\to c$ and simultaneous weak limits $U,V$ after the same interior cutoff as in Lemma~\ref{lem:retention}.
We know $U\ne0$. For the second vector the forcing is bounded, so \eqref{eq:smallenergy} still gives $\eta_j\|V_j\|_1\to0$.
Passing to distributions in the cutoff equation gives
\[
 (L_v-z_*)V=cU.
\]
Off $\supp v$ the field $U$ vanishes, hence so does $V$. Near $\supp v$ the cutoff equals one. Thus $V$ is solenoidal.
If $c\ne0$ we obtain the forbidden chain. Consequently $c=0$.

Now both sequences are approximate eigenvectors at $z_*$. Their limits are collinear.
Choose fixed complex coefficients of squared moduli summing to one that cancel these limits.
The same combination of the original vectors has norm one by orthonormality and residual tending to zero in order $-s$.
Its localized weak limit vanishes, contradicting Section~\ref{sec:escape}.
This proves algebraic simplicity. In the real construction complex conjugation preserves the disk and the operator, so the unique eigenvalue is real.
For fixed $v$ convergence to $z_*$ follows from the same closed-disk argument.
This proves Theorems~\ref{thm:main} and~\ref{thm:any}.

\subsection{Changing the conductor after fixing the pair}
Choose the pair in Corollary~\ref{cor:ball} by the whole-space construction, with both supports and the test $\psi$ strictly inside the prescribed ball.
Fix a smooth conductor containing its closure and fix one wall condition.
Proposition~\ref{prop:contour} applies in this conductor, but its constant can differ from the whole-space one.
We must not choose $h$ again.

Fix $z\in\Gamma$. For $\eta_j\downarrow0$ and $w_j\to v$ smoothly, the outputs $R_j(z)B_0$ are bounded at order $-s$ in this conductor.
By \eqref{eq:smallenergy}, $\eta_j$ times their form norms tends to zero.
Use an interior cutoff equal to one near the closed ball. Its product with the output is bounded in $H^{-s}$ on a common flat torus by interior transfer.
In \eqref{eq:cuterror} the first term equals $B_0$, not zero. The second tends to zero by smooth convergence on the cutoff transition.
The last tends to zero by \eqref{eq:smallenergy}. Thus any localized weak limit $b$ satisfies
\[
 (z-L_v)b=B_0,\qquad \diver b=0.
\]
Indeed $z\ne0$, so the equation gives $b=0$ off $\supp v\cup\supp B_0$.
The cutoff preserves divergence near both supports.
All such limits can be compared on one flat torus by extension from inside the ball.
The difference of any two, including one from free space, solves the homogeneous equation on that torus.
By \eqref{eq:outside} its exterior component vanishes, and the return equation \eqref{eq:return} has no nonzero fixed vector on $\Gamma$.
Hence the scalar pairing with $\psi$ converges to the same value in each setting, by weak subsequence compactness and uniqueness.

The uniform contour bound in each fixed setting permits dominated convergence in the integral for $(\Pi B_0,\psi)$.
The free-space lower bound from \eqref{eq:pair} after normalization survives in the limit.
Half that bound holds for all sufficiently small $\eta$ and nearby velocities in the chosen conductor, by the diagonal contradiction of Proposition~\ref{prop:contour}.
Thus \eqref{eq:alltime} applies with constants allowed to depend on the conductor.

\subsection{Measuring only inside a round ball}
Rescale the conductor to the unit ball. The solution $B$ lies in $H^1(\R^3)$ at positive times and the seed does also.
It is globally solenoidal and curl-free outside.
Reflect its exterior one-form by inversion $I(x)=x/|x|^2$. Set $C=B$ outside and $C=DI^{\mathsf T}(B\circ I)$ inside.
Since $DI$ is $|x|^{-2}$ times an orthogonal reflection,
\[
 \|C\|_{\rm in}^2=\int_{|y|>1}|y|^{-2}|B(y)|^2\,dy\le\|B\|_{\rm out}^2.
\]
Here both norms are $L^2$ norms. The pullback is closed on interior annuli by smooth approximation and the chain rule.
Tangential traces agree at radius one since $DI$ fixes tangent vectors there. Integration by parts cancels the surface terms in the curl.
There is no contribution at the center. A cutoff changing from zero to one between radii $h$ and $2h$ has gradient of $L^2$ norm $O(h^{1/2})$.
The error against a smooth test is bounded by that norm times the local $L^2$ norm of $C$ and the test supremum.
Thus $\curl C=0$ globally. Plancherel gives $(B,C)=0$ because their transforms are perpendicular and parallel to the frequency, respectively.
It follows that
\[
 \|B\|_{\rm out}^2=-(B,C)_{\rm in}\le\|B\|_{\rm in}\|B\|_{\rm out}.
\]
The total norm is at most $\sqrt2$ times the interior norm. This proves Corollary~\ref{cor:ball}.
\section{The cost of stretching}

\begin{proof}[Proof of Proposition~\ref{prop:upper}]
On a fixed interval $[0,T]$ transport the field at each time to the end of the interval by the ideal flow.
Only diffusion then changes the transported field. It need not decrease its norm, but the possible increase costs a factor that tends to one.

Let $P_t$ denote pushforward of vector fields by $\Phi_t$, with the identity in the vacuum.
It acts on the full space $H$ of Section~\ref{sec:forms}. Indeed it preserves $V$ and is bounded in $L^2$ by change of variables.
It also preserves $D(\mathcal A)$. On a closed manifold this follows from $H^2$ regularity.
In the other cases $P_t u-u$ for $u\in D(\mathcal A)$ has compact interior support and belongs to $H^2$ by interior regularity.
Such fields are in $D(\mathcal A)$ by integration by parts.

For $0\le b\le T$ we claim that
\begin{equation}\label{eq:physicalpush}
 D_b=P_b\mathcal A P_{-b},\qquad
 \re(D_b u,u)_H\ge -C_T\|u\|_H^2\quad(u\in D(\mathcal A)).
\end{equation}
In the interior the principal symbol is a positive definite quadratic form in the covector times the identity.
Indeed the change of coordinates transforms the metric, and the two fiber maps cancel in the highest derivatives.
On compact interior sets ellipticity is uniform in $b$, and all coefficients and their first derivatives are bounded.
Write the second derivatives in divergence form with the metric connection.
For fields supported on such a set, integration by parts gives a lower bound
\[
 c_T\|\nabla u\|_2^2-C_T\|u\|_2\big(\|\nabla u\|_2+\|u\|_2\big).
\]
This proves the claim there and also on a closed manifold.

At a wall we do not need a local formula for the diffusion operator.
Take real $\chi_1,\chi_2$ with $\chi_1^2+\chi_2^2=1$, equal to $(1,0)$ near $\supp v$ and $(0,1)$ off a compact interior set.
Use the cosine and sine of a smooth angle. Both multipliers preserve $D(\mathcal A)$ since each differs from a constant by an interior cutoff.
The commutator $[\mathcal A,\chi_i]$ is the usual interior first-order expression, by integration by parts on the cutoff term.
Its coefficients vanish near $\supp v$, where the cutoffs are constant.
Thus $P_b$ commutes with the cutoffs, and conjugation leaves the commutator unchanged.
Consequently
\[
 2\Big(\sum_i\chi_iD_b\chi_i-D_b\Big)
 =\sum_i[\chi_i,[\mathcal A,\chi_i]]
\]
is bounded on $H$, since the right side has order zero and interior support.
Also $D_b\chi_2 u=\mathcal A\chi_2 u$. Both $\chi_2 u$ and $\mathcal A\chi_2 u$ vanish near the moving region by the interior formula.
Use positivity on this term and the interior bound on $\chi_1 u$ to obtain \eqref{eq:physicalpush}.
The same argument works in free space.

For solenoidal $B\in H$ set $U(t)=P_{T-t}S_{\eta,v}(t)B$.
At positive times the semigroup takes values in $D(\mathcal A)$.
On this domain $\partial_b P_b u=P_b(-[v,u])$ in $H$, by the flow formula and local $H^1$ approximation on the moving region.
This derivative cancels the ideal part of the induction equation, so $U'=-\eta D_{T-t}U$.
Apply \eqref{eq:physicalpush} to the derivative of $\|U\|_H^2$ and use continuity at zero.
Volume preservation gives $\|P_T\|\le\sup_x\|D\Phi_T(x)\|$, since the supremum is at least one by the determinant condition.
We obtain on solenoidal fields
\begin{equation}\label{eq:block}
 \|S_{\eta,v}(T)\|_{2\to2}\le e^{\eta C_T T}\sup_x\|D\Phi_T(x)\|.
\end{equation}
Iterate on complete intervals of length $T$. On the remaining interval the direct energy estimate costs at most $\exp(T\|\operatorname{sym}\nabla v\|_\infty)$.
Take the upper logarithmic rate in time and then the upper limit as $\eta\downarrow0$.
The result is at most $T^{-1}\log\sup_x\|D\Phi_T(x)\|$. Now let $T\to\infty$.
The lower bound \eqref{eq:amp} for the ball examples exceeds $(1-\eps)\Lambda^+(v)$ in exponential rate, for arbitrarily small $\eps$.
This proves sharpness.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:entropy}]
We first compare entropy with two-sided stretching. Put $f=\Phi_1$ and fix an integer $n\ge1$.
For sufficiently small $r$, the image under $f^n$ of each radius-$r$ ball lies in a translated derivative ellipsoid enlarged by a radius-$r$ ball.
This follows in Euclidean lifts from uniform continuity of $Df^n$. The threshold for $r$ can depend on $n$.
If $\sigma_1\ge\sigma_2\ge\sigma_3$ are the singular values at the center, the enclosing box has sides $2r(1+\sigma_i)$.
Cubes of side $r$ fit inside balls of radius $r$. Thus the number of such balls needed is at most
\[
 C\prod_i\max(1,\sigma_i)=C\max(\sigma_1,\sigma_3^{-1})
 \le C M_n,\qquad M_n=\max_{\pm}\sup_x\|Df^{\pm n}(x)\|.
\]
Here $C$ is absolute and the equality uses $\prod_i\sigma_i=1$.

Start with $N_r$ balls covering the torus and repeat this covering of each image for $j$ blocks.
There are at most $N_r(CM_n)^j$ itineraries. Two points with the same itinerary stay within $2r$ at block times.
At intermediate times the distance is at most $2r\max_{0\le i<n}\operatorname{Lip}(f^i)$.
For any separation scale choose $r$ so that this last bound is smaller than the scale.
Each itinerary then contains at most one member of a separated set over $jn$ iterates.
Rounding up to a whole block gives the same exponential bound for arbitrary lengths.
By the separated-set definition, $h(v)\le n^{-1}\log(CM_n)$. Letting $n\to\infty$ gives $h(v)\le\Lambda(v)$.

We next convert growth in negative order to growth in $L^1$.
Use the velocity and seed of Theorem~\ref{thm:main} and put $B(t)=S_{\eta,v}(t)B_0$, $\delta_0=\eps/12$.
By \eqref{eq:gap}, \eqref{eq:alltime} and \eqref{eq:block},
\[
 \|B(t)\|_{-s}\ge c e^{(1-\delta_0)Lt},\qquad
 \|B(t)\|_{L^2}\le C e^{(1+\delta_0)Lt}.
\]
For the second estimate first fix $T$ with $T^{-1}\log\sup_x\|D\Phi_T(x)\|<(1+\delta_0/2)L$ using \eqref{eq:globalstretch}.
Then decrease $\eta_0$ so that $\eta_0 C_T<\delta_0 L/2$. The remaining interval costs a fixed factor as before.

Normalize torus volume temporarily. Split the Fourier sum for the squared order $-s$ norm at frequency $R\ge1$.
Each coefficient is bounded by the $L^1$ norm, and a dyadic shell of radius $r\ge1$ contains at most $Cr^3$ frequencies.
Summing the weights $(1+|\xi|^2)^{-s}$ below $R$ and using Parseval above it gives
\[
 \|B\|_{-s}^2\le C R^{3-2s}\|B\|_{L^1}^2+C R^{-2s}\|B\|_{L^2}^2.
\]
Take $R=(\|B\|_{L^2}/\|B\|_{L^1})^{2/3}$ for $B\ne0$. Since $s=1/3$, this yields
\[
 \|B\|_{-s}\le C\|B\|_{L^1}^{2/9}\|B\|_{L^2}^{7/9}.
\]
Solving for the $L^1$ norm gives the lower exponent $a=(1-8\delta_0)L$.
It exceeds $L/3>A$ and $(1-\eps)\Lambda(v)\ge(1-\eps)h(v)$.
The normalized $L^q$ norms dominate the $L^1$ norm. Restoring volume costs a bounded factor uniform for $1\le q\le2$.

Finally use Klapper and Young \cite[Theorem 1, equation (5), and the periodic extension in Section 7]{KY}.
The diffusivity is spatially constant with magnetic Reynolds number $R_m=\eta^{-1}$.
For every integer $k\ge2$ the steady velocity is $C^{k+1}$ and the fixed seed is $C^k$, both divergence-free.
Their estimate for this same pair gives
\[
 \limsup_{\eta\downarrow0}\limsup_{n\to\infty,\ n\in\mathbb N}
 n^{-1}\log\|B(n)\|_{L^1}\le h(v)+\Lambda^+(v)/k.
\]
At fixed $\eta$ the continuous-time lower rate cannot exceed the integer-time upper rate.
Now let $k\to\infty$. This gives the claimed chain of inequalities and in particular $h(v)>0$ for our examples.
The upper bound applies to every smooth pair, and the examples in a prescribed ball give ratios greater than $1-\eps$.
\end{proof}

\section*{Acknowledgments}
This work was produced with material assistance from Beyond, a research system operated by Nth Research Collective.
Beyond assisted with the construction, the development and checking of the proofs, the literature search and the text.
The author accepts full responsibility for all mathematical claims and proofs. This preprint has not been peer reviewed.

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}


\begin{thebibliography}{99}
\bibitem{AE} W. Arendt and A. F. M. ter Elst,
From forms to semigroups, \arx{1104.1013v1} (2011).
\bibitem{AZRS} V. I. Arnol'd, Ya. B. Zel'dovich, A. A. Ruzmaikin and D. D. Sokolov,
A magnetic field in a stationary flow with stretching in Riemannian space,
\emph{Sov. Phys. JETP} \textbf{54} (1981), 1083--1086.
\bibitem{BEP} I. Benaroya, A. Enciso and D. Peralta-Salas,
Generic Anosov flows are kinematic fast dynamos, \arx{2612.37561v1} (2026).
\bibitem{CL} C. Chicone and Y. Latushkin,
The geodesic flow generates a fast dynamo: an elementary proof,
\emph{Proc. Amer. Math. Soc.} \textbf{125} (1997), 3391--3396.
\bibitem{Alpha} M. Coti Zelati, M. Sorella and D. Villringer,
Alpha-unstable flows and the fast dynamo problem, \arx{2504.00855} (2025).
\bibitem{CSVperiodic} M. Coti Zelati, M. Sorella and D. Villringer,
A fast dynamo on the three-torus, \arx{2603.09861v3} (2026).
\bibitem{CSVsteady} M. Coti Zelati, M. Sorella and D. Villringer,
Smooth autonomous fast dynamo action on the three-torus, \arx{2609.04153v2} (2026).
\bibitem{DFLM} G. Del Nin, D. Faraco, S. Lindberg and F. Mengual,
Turbulent dynamos on bounded domains and their generalization to the geometric transport equation, \arx{2605.20451v1} (2026).
\bibitem{Hunter} J. K. Hunter, Notes on partial differential equations,
\href{https://www.math.ucdavis.edu/~hunter/pdes/ch3.pdf}{Chapter 3} and
\href{https://www.math.ucdavis.edu/~hunter/pdes/ch4.pdf}{Chapter 4}, University of California, Davis.
\bibitem{KY} I. Klapper and L.-S. Young,
Rigorous bounds on the fast dynamo growth rate involving topological entropy,
\emph{Comm. Math. Phys.} \textbf{173} (1995), 623--646.
Numbering refers to the \href{https://math.nyu.edu/~lsy/papers/dynamo.pdf}{authors' manuscript}.
\bibitem{Navarro} V. Navarro-Fern\'andez,
Exponential growth and decay in the ideal induction equation, \arx{2608.05997v1} (2026).
\bibitem{Niebel} L. Niebel, A fast dynamo with zero topological entropy, \arx{2608.02586v3} (2026).
\bibitem{Rowan} K. Rowan, A subsequentially fast dynamo on $\T^3$, \arx{2505.23936} (2025).
\bibitem{Random} K. Rowan, An AI-discovered smooth random fast dynamo on $\T^3$, \arx{2608.20105v1} (2026).
\bibitem{SV} M. Sorella and D. Villringer, A limsup fast dynamo on $\T^3$, \arx{2511.23024} (2025).
\end{thebibliography}
\end{document}